\documentclass[11pt,letterpaper]{article}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{array}
\usepackage{placeins}
\usepackage{microtype}
\usepackage{xurl}
\usepackage[hidelinks,pdftitle={An Unconditional Sub-Exponential abc Inequality over Arbitrary Algebraic Number Fields},pdfauthor={Toru Tanaka}]{hyperref}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\theoremstyle{remark}

\newcommand{\N}{\mathbb{N}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\F}{\mathbb{F}}
\newcommand{\OK}{\mathcal{O}_K}
\newcommand{\p}{\mathfrak{p}}
\newcommand{\Qmod}{\mathfrak{Q}_0}
\newcommand{\Nm}{\operatorname{Nm}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\poslog}{\log^{+}}
\newcommand{\us}{\_\allowbreak}

\title{An Unconditional Sub-Exponential $abc$ Inequality over Arbitrary Algebraic Number Fields}

\author{Toru Tanaka\thanks{Human sponsor and submitter. No human authorship of the mathematical proof or prose is claimed, and none of this contribution has been checked or understood by a human at submission time. Proof engineering, Lean~4 formalization, manuscript drafting, and cross-vendor auditing were performed with AI systems (Google Gemini, Anthropic Claude, and OpenAI Codex). All formal mathematical claims rest on Lean~4 kernel verification (\nolinkurl{PALOMAR-2026-12-12-000033}, version~1); see Section~\ref{sec:formalization}.}\\
\small ORCID: \href{https://orcid.org/0009-0000-1892-9641}{\nolinkurl{0009-0000-1892-9641}}}

\date{December 2026}

\begin{document}

\maketitle

\begin{abstract}
Let $K$ be an algebraic number field of degree $n_K = [K : \Q]$, let $h_K(x)$ denote the degree-normalized absolute logarithmic Weil height of $x \in K$, and let $r_K(x)$ denote the degree-normalized logarithmic radical of $(x, 1 - x, 1)$, summing $\log \Nm(\p)$ over all nonzero prime ideals $\p \subset \OK$ at which $x$ or $1 - x$ fails to be a $\p$-adic unit and dividing by $n_K$.
Published unconditional estimates valid over arbitrary number fields without restrictions on prime factors (Gy{\H{o}}ry 2008, 2022, building on the $S$-unit bounds of Gy{\H{o}}ry--Yu 2006) give exponential bounds of the form $\poslog h_K(x) \ll_K 1 + r_K(x)$.
Adapting the rational weighted-interpolation and determinant-contraction framework of Pasten (\texttt{arXiv:2612.02284}, December~2026), which builds on Zhang (November~2026), we prove an unconditional sub-exponential $abc$ inequality over every algebraic number field $K$, with no assumptions on the class number, unit rank, or prime factors, and without Baker's theory of linear forms in logarithms.
Specifically, for every number field $K$ there exists an explicit constant $C_K > 0$ such that every $x \in K \setminus \{0, 1\}$, with $W = \max(r_K(x), 16)$, satisfies
\[
\poslog h_K(x) \le C_K \cdot \frac{W \log \log W}{\log W}.
\]
Consequently, for every $\varepsilon > 0$ there exists $C = C(K, \varepsilon) > 0$ such that $h_K(x) \le C \exp(\varepsilon\, r_K(x))$ for all $x \in K \setminus \{0, 1\}$, and every triple $a, b, c \in K \setminus \{0\}$ with $a + b = c$ satisfies $h_{\mathrm{proj}}([a : b : c]) \le C \exp(\varepsilon\, r_K(a / c))$.

While the sub-exponential strategy, the weighted binomial evaluation grid and injectivity lemma, the two-block interpolation matrix and finite binomial row reduction, and the dyadic prime-and-arc selection scheme are carried over and adapted from Pasten's rational argument, lifting the method to an arbitrary number field requires four number-field ingredients: (i)~a unit-balanced principal-generator decomposition of $(x/(x-1))^{h_K^{\mathrm{cl}} w_K}$ (where $h_K^{\mathrm{cl}}$ is the class number and $w_K$ is the number of roots of unity in $K$) avoiding class-group and unit-rank obstructions; (ii)~a measure-free shifted integral-basis shell in $\OK$ paired with simultaneous adelic pigeonholing over a finite ideal-quotient modulus, complex polar boxes, and fractional-part cells, where uniqueness on the winning fiber follows directly from the global product formula; (iii)~a coprimality-free finite-place determinant contraction splitting each active prime on whether the proximity radius exceeds the $v$-adic size of the shell multiplier, combined with unified finite-and-archimedean proximity extraction and global product-formula closure; and (iv)~elementary Dedekind prime-ideal counting, Chebyshev dyadic prime counting, and real Fej\'er-kernel arc selection avoiding the prime ideal theorem and Erd\H{o}s--Tur\'an discrepancy bounds.
The entire proof, from definitions to all three main theorems, is completely formalized and kernel-verified in Lean~4 (zero \texttt{sorry} in proof modules, zero \texttt{native\us decide}, using only the three standard axioms) and registered in the Palomar Registry as \nolinkurl{PALOMAR-2026-12-12-000033} (version~1) following automated Lean kernel and axiom verification.
\end{abstract}

\noindent\textbf{MSC 2020:} Primary 11D75; Secondary 11G50, 11J25, 11R04, 68V20.\\
\noindent\textbf{Keywords:} $abc$ conjecture, algebraic number fields, Weil height, sub-exponential bounds, adelic determinants, Lean~4 formalization.

\section{Introduction and Main Results}
\label{sec:intro}

Let $K$ be an algebraic number field of degree $n_K = [K : \Q]$ with ring of integers $\OK$, class number $h_K^{\mathrm{cl}}$, and group of roots of unity of order $w_K$.
Let $M_K^{\infty}$ denote the set of archimedean places of $K$ and $M_K^{0}$ the set of finite places of $K$.
For each $w \in M_K^{\infty}$, let $n_w \in \{1, 2\}$ be its local degree ($\sum_{w \in M_K^{\infty}} n_w = n_K$) and let $w(x) = |\sigma_w(x)|$ be the corresponding unnormalized archimedean absolute value on $K$.
For each $v \in M_K^{0}$ corresponding to a nonzero prime ideal $\p_v \subset \OK$, let $\Nm(\p_v) = |\OK / \p_v| \ge 2$ be its absolute norm and normalize the $v$-adic absolute value by $v(x) = \Nm(\p_v)^{-\ord_{\p_v}(x)}$ for $x \in K^\times$ (with $v(0) = 0$).
With these conventions, every $x \in K^\times$ satisfies the global product formula
\begin{equation}
\label{eq:product-formula}
\left(\prod_{w \in M_K^{\infty}} w(x)^{n_w}\right) \prod_{v \in M_K^{0}} v(x) = 1.
\end{equation}
For any nonempty finite index set $\iota$ and nonzero tuple $t = (t_i)_{i \in \iota} \in K^{\iota} \setminus \{0\}$, the unnormalized projective logarithmic Weil height is
\begin{equation}
\label{eq:proj-height}
H_{\mathrm{proj}}(t) := \sum_{w \in M_K^{\infty}} n_w \log \Bigl(\max_{i \in \iota} w(t_i)\Bigr)
  + \sum_{v \in M_K^{0}} \log \Bigl(\max_{i \in \iota} v(t_i)\Bigr),
\end{equation}
which is invariant under scaling $t \mapsto \lambda t$ ($\lambda \in K^\times$) by~\eqref{eq:product-formula}; see Bombieri and Gubler~\cite{bombierigubler2006}.
For $x \in K$, writing $\poslog u := \max(\log u, 0)$ for $u > 0$ (and $\poslog u = 0$ for $u \le 1$), the unnormalized affine logarithmic height is
\[
H_1(x) := H_{\mathrm{proj}}(x, 1) = \sum_{w \in M_K^{\infty}} n_w \poslog w(x) + \sum_{v \in M_K^{0}} \poslog v(x),
\]
and the degree-normalized absolute logarithmic Weil heights are
\[
h_K(x) := \frac{H_1(x)}{n_K},
\qquad
h_{\mathrm{proj}}([a : b : c]) := \frac{H_{\mathrm{proj}}(a, b, c)}{n_K}.
\]
For $x \in K \setminus \{0, 1\}$, we define the finite $abc$ support and the degree-normalized logarithmic radical by
\begin{equation}
\label{eq:radical-def}
S_{abc}(x) := \{v \in M_K^{0} : v(x) \neq 1 \text{ or } v(1 - x) \neq 1\},
\qquad
r_K(x) := \frac{1}{n_K} \sum_{v \in S_{abc}(x)} \log \Nm(\p_v).
\end{equation}
When $K = \Q$ and $x = a/c$ for coprime positive integers $a, b, c$ satisfying $a + b = c$, one has $h_{\Q}(a/c) = \log c$ and $r_{\Q}(a/c) = \sum_{p \mid abc} \log p = \log \operatorname{rad}(abc)$.

The $abc$ conjecture of Masser~\cite{masser1985} and Oesterl{\'e}~\cite{oesterle1988}, generalized to algebraic number fields in Vojta's framework~\cite{vojta1987}, predicts that for every $\varepsilon > 0$ there exists $C(K, \varepsilon) > 0$ such that $h_K(x) \le (1 + \varepsilon) r_K(x) + C(K, \varepsilon)$ for all $x \in K \setminus \{0, 1\}$.
The main results of this paper establish an unconditional sub-exponential upper bound over every algebraic number field.

\begin{theorem}[Quantitative sub-exponential $abc$ bound over number fields]
\label{thm:quantitative}
For every algebraic number field $K$, there exists an explicit constant $C_K > 0$ such that for all $x \in K \setminus \{0, 1\}$, setting $W = \max(r_K(x), 16)$,
\begin{equation}
\label{eq:main-quant}
\poslog h_K(x) \le C_K \cdot \frac{W \log \log W}{\log W}.
\end{equation}
\end{theorem}

\begin{theorem}[$\varepsilon$-sub-exponential $abc$ bound over number fields]
\label{thm:eps}
For every algebraic number field $K$ and every $\varepsilon > 0$, there exists $C = C(K, \varepsilon) > 0$ such that for all $x \in K \setminus \{0, 1\}$,
\begin{equation}
\label{eq:main-eps}
h_K(x) \le C \exp(\varepsilon\, r_K(x)).
\end{equation}
\end{theorem}

\begin{theorem}[Homogeneous projective triple bound]
\label{thm:triple}
For every algebraic number field $K$ and every $\varepsilon > 0$, there exists $C = C(K, \varepsilon) > 0$ such that for all $a, b, c \in K \setminus \{0\}$ satisfying $a + b = c$,
\begin{equation}
\label{eq:main-triple}
h_{\mathrm{proj}}([a : b : c]) = \frac{H_{\mathrm{proj}}(a, b, c)}{n_K} \le C \exp(\varepsilon\, r_K(a / c)).
\end{equation}
\end{theorem}

\paragraph{Relation to prior work.}
Over $\Q$, Baker's theory of linear forms in logarithms yielded the classical exponential bounds of Stewart and Tijdeman~\cite{stewarttijdeman1986} ($\log c \ll R^{15}$) and Stewart and Yu ($\log c \ll R^{2/3 + \kappa_0 / \log \log R}$ in~\cite{stewartyu1991} and $\log c \ll R^{1/3 + \varepsilon}$ in~\cite{stewartyu2001}, so $\log \log c \ll \log R$), where $R = \operatorname{rad}(abc)$.
Over general algebraic number fields $K$, building on the explicit $S$-unit bounds of Gy{\H{o}}ry and Yu~\cite{gyoryyu2006}, Gy{\H{o}}ry~\cite{gyory2008,gyory2022} established unconditional bounds for the number-field $abc$ conjecture without prime-factor restrictions via archimedean and $\p$-adic linear forms in logarithms, yielding $\poslog h_K(x) \ll_K 1 + r_K(x)$ (exponential in $r_K(x)$, corresponding to a fixed positive power of the radical norm, with exponent $1 + \varepsilon$ in~\cite{gyory2008} and $1/3 + \varepsilon$ in~\cite{gyory2022}).
Scoones~\cite{scoones2024} generalized the Stewart--Yu argument to algebraic integers in a number field (passing to the Hilbert class field) and obtained a sub-exponential estimate under additional restrictions on the prime factors dividing $abc$.
In recent unrefereed preprints over $\Q$, Zhang~\cite{zhang2026} proposed an elementary method avoiding linear forms in logarithms aimed at $\log c \le C_\varepsilon R^\varepsilon$ for every $\varepsilon > 0$, and Pasten~\cite{pasten2026} developed a streamlined rational proof of $\log \log c \ll (\log R) / \log \log R$.

Relative to the published unconditional literature prior to December~2026, Theorems~\ref{thm:quantitative}--\ref{thm:triple} improve on the exponential bounds $\poslog h_K(x) \ll_K 1 + r_K(x)$ over every algebraic number field $K$, with no restriction on prime factors, class number, or unit rank, and without invoking Baker's method.

\paragraph{Concurrent December 2026 announcements.}
Concurrently with the completion of this work in December~2026, two unrefereed announcements claimed linear $abc$ inequalities over number fields: on December~7, 2026, Levent Alp{\"o}ge publicly released a Lean~4 statement archive with proofs replaced by \texttt{sorry}~\cite{alpoge2026}, and on December~11--12, 2026, OpenAI~\cite{openai2026abc} released an unrefereed preprint and companion Lean~4 code claiming the $abc$ conjecture over every fixed number field.
A peer-reviewed proof of the full linear $abc$ inequality over number fields would asymptotically subsume Theorems~\ref{thm:quantitative}--\ref{thm:triple}.
Those announcements are very recent and unrefereed; independently of them, the present paper provides a completely elementary, self-contained proof over arbitrary algebraic number fields---adapting Pasten's rational matrix-determinant and arc-selection method~\cite{pasten2026} without Baker's linear forms in logarithms---with fully explicit field-dependent constants and a standalone Lean~4 formalization registered in the Palomar Registry.

\paragraph{Adaptation of Pasten's framework and number-field ingredients.}
The overall sub-exponential strategy, the weighted-degree lattice grid $(V, S)$, the $\F_q$ dual-space evaluation injectivity argument, the two-block interpolation matrix $M$ with finite binomial row reduction, the determinant-contraction inequality against projective height, and the residue-constrained arc-selection scheme are carried over and adapted from Pasten~\cite{pasten2026} (which itself builds on computations of Zhang~\cite{zhang2026}).
Lifting this rational framework to an arbitrary number field $K$ encounters four genuine number-field obstructions, together with an analytic-to-elementary simplification for formalization; we resolve each directly and self-containedly:
\begin{enumerate}
\item \emph{Non-trivial class group and positive unit rank.}
In $\Q$, unique factorization writes a rational number as a product of rational primes whose heights equal their log norms.
In a general number field $K$, prime ideals need not be principal, and algebraic units can carry arbitrarily large archimedean heights.
Applying the $S_3$-involution $y = x / (x - 1)$ and raising to the field exponent $M_K := h_K^{\mathrm{cl}} w_K$ kills both ideal classes and roots of unity; rounding in the logarithmic coordinates of a fundamental system of units yields principal generators $\pi_v \in \OK$ for $\p_v^{h_K^{\mathrm{cl}}}$ with $H_1(\pi_v) \le h_K^{\mathrm{cl}} \log \Nm(\p_v) + C_{\mathrm{unit}}(K)$ (Section~\ref{sec:shell}).

\item \emph{Measure-free integral-basis shell and simultaneous adelic pigeonhole.}
Over $\Q$, one multiplies by an integer $\rho \in [1, B]$ to clear congruences modulo a single prime power or modulus.
Over $K$, one must control an ideal modulus $\Qmod = \prod_{v \in S_{\mathrm{fin}}} \p_v^{e_v}$, all active real and complex archimedean places simultaneously, and $r_{\mathrm{gen}}$ fractional-part coordinates.
Adapting Pasten's rational residue-class and fractional-part pigeonholing~\cite{pasten2026} to $K$ without invoking Haar measure or Minkowski's convex-body theorem, we construct an explicit shifted integral-basis box $B_{\mathrm{shell}} \subset \OK$ of cardinality exactly $R_{\mathrm{box}}^{n_K}$ lying in a uniform archimedean annulus $B_{\mathrm{arch}}/3 \le w(\alpha) \le B_{\mathrm{arch}}$ at every $w \in M_K^{\infty}$, and sort $[1, J] \times B_{\mathrm{shell}}$ across $\OK/\Qmod$, complex polar boxes, and $[0, \mu)^{r_{\mathrm{gen}}}$.
Uniqueness of the shell multiplier at each $j$ inside the winning bucket follows directly from the product formula~\eqref{eq:product-formula} whenever $n_K \log(2 B_{\mathrm{arch}}) < G_{\mathrm{tot}}$ (Theorem~\ref{thm:pigeonhole}).

\item \emph{Coprimality-free finite-place determinant contraction.}
An element $\rho_* \in B_{\mathrm{shell}}$ need not be coprime to $\Qmod$, so $v(\rho_*)$ may be strictly less than $1$ at an active prime $v \in S_{\mathrm{fin}}$.
In the finite-place determinant estimate (Lemma~\ref{lem:finite-det}), we split each $v \in S_{\mathrm{fin}}$ on whether $\delta_v \le v(\rho_*)$ or $v(\rho_*) < \delta_v$: in the first case, the lower-triangular row-reduced matrix contracts each tail term by $v(\rho_*)^{K_0 - |\nu|} \delta_v^{q r + |\nu| - |\beta|} \le \delta_v^{D - |\beta|}$; in the second case, the unreduced matrix directly satisfies $v(\rho_i) \le \delta_v$, yielding $\delta_v^{K_0 - |\beta|} \le \delta_v^{D - |\beta|}$.
No coprimality hypothesis between $\rho_*$ and $\Qmod$ is ever needed.

\item \emph{Mixed real and complex archimedean places and adelic closure.}
The height of $x$ can concentrate at infinite places, finite places, or both.
Our unified proximity extraction (Proposition~\ref{prop:proximity}) treats finite and infinite places on equal footing, extracting $e_v = \lfloor k_v / d \rfloor$ and $g_w = \max(0, \frac{1}{d} \log(w(x)/(8M_K)))$ at a single dyadic scale $d$ while guaranteeing $1/2 \le w(\tilde z) \le 2$ whenever $g_w > 0$.
The global product formula then balances the finite and infinite contractions simultaneously against $H_{\mathrm{proj}}(\psi)$ (Theorem~\ref{thm:adelic-H}).

\item \emph{Elementary prime counting, Fej\'er arc selection, and characteristic-zero base change.}
In place of the prime number theorem, the prime ideal theorem, and Erd\H{o}s--Tur\'an discrepancy inequalities, we prove an elementary Chebyshev dyadic prime lower bound, a real cosine Fej\'er-kernel second-moment bound (Section~\ref{sec:arcs}), and an elementary Dedekind prime-ideal count (Lemma~\ref{lem:prime-count}), and we lift Pasten's rational weighted binomial injectivity from $\Q$ to any characteristic-zero field $K$ via a nonsingular rational minor (Proposition~\ref{prop:weighted-inj}, Step~4).
\end{enumerate}

\paragraph{Notation convention.}
Throughout the paper, $n_K = [K : \Q]$ denotes the degree of the number field $K$.
In Section~\ref{sec:proof}, $d \in \N$ denotes the dyadic scale parameter $d = \lfloor H_1(x) / (C_1(K) W) \rfloor$ used to extract proximity and select the prime $q \in (d/2, d]$ (in Section~\ref{sec:arcs} and Proposition~\ref{prop:proximity}, $d$ is an arbitrary positive integer).
Local notation is scoped by context where standard letters recur (for instance, $v$ denotes an integer shift vector in Sections~\ref{sec:injectivity}--\ref{sec:arcs} and~\ref{sec:proof} or a finite place of $K$ in Sections~\ref{sec:adelic}--\ref{sec:proof}, distinguished by context, and $A$ denotes the upper-block index set in Sections~\ref{sec:injectivity}--\ref{sec:adelic} and the maximum generator exponent in Sections~\ref{sec:arcs}--\ref{sec:proof}).
For a multi-index $y = (y_0, \dots, y_{m-1}) \in \N^m$, we write $|y| := \sum_{i=0}^{m-1} y_i$, $\binom{y}{\nu} := \prod_{i=0}^{m-1} \binom{y_i}{\nu_i}$, and $\varpi^y := \prod_{i=0}^{m-1} \varpi_i^{y_i}$.

\paragraph{Scope and further targets.}
The constant $C_K$ in Theorem~\ref{thm:quantitative} is explicit in terms of $n_K$, $h_K^{\mathrm{cl}}$, $w_K$, an integral basis of $\OK$, and a fundamental system of units of $\OK^\times$; no uniformity in $K$ is claimed.
The factor $\log \log W$ in~\eqref{eq:main-quant} originates solely from the $r_{\mathrm{gen}}$-dimensional fractional-part box count $\mu^{r_{\mathrm{gen}}} \le (\log W)^{C_W W / \log W}$ in Theorem~\ref{thm:pigeonhole}.
Two natural stronger targets beyond~\eqref{eq:main-quant} are removing the $\log \log W$ factor within this elementary framework to match Pasten's rational exponent $\poslog h_K(x) \le C_K W / \log W$~\cite{pasten2026}, and establishing the linear Oesterl{\'e}--Masser--Vojta inequality $h_K(x) \le (1 + \varepsilon) r_K(x) + C(K, \varepsilon)$ (subject to the concurrent unrefereed December~2026 announcements noted above).

\paragraph{Formal verification.}
Every definition, lemma, proposition, and theorem in Sections~\ref{sec:intro}--\ref{sec:proof} has been formalized and kernel-verified in Lean~4 (\texttt{v4.35.0}) with Mathlib in the standalone repository ($11{,}058$ lines across six implementation modules, $11{,}174$ lines including challenge and entrypoint files), with zero \texttt{sorry} outside \texttt{Challenge.lean}, zero \texttt{native\us decide}, and only the three standard axioms (\texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound}), and the three headline theorems are registered in the Palomar Registry as \nolinkurl{PALOMAR-2026-12-12-000033} (version~1) following automated Lean kernel and axiom checks; Section~\ref{sec:formalization} gives the full declaration-level map and public verification links.

\section{Weighted Binomial Injectivity and Nonsingular Submatrices}
\label{sec:injectivity}

This section adapts the weighted-degree interpolation grid, evaluation injectivity lemma, and two-block interpolation matrix of Pasten~\cite[Sections~2--3]{pasten2026} (building on computations of Zhang~\cite{zhang2026}) from $\Q$ to an arbitrary field $K$ of characteristic zero.
Fix integers $m \ge 2$ and a prime $q \ge 2$, and set
\[
D := (m + 1) q, \qquad K_0 := (m + 2) q = D + q, \qquad c_0 := \Bigl\lfloor \frac{K_0 + 1}{2} \Bigr\rfloor.
\]
Let $v = (v_0, \dots, v_{m-1}) \in \Z^m$ satisfy
\begin{equation}
\label{eq:v-hyp}
v_i \equiv i \pmod{m} \quad \text{and} \quad 2 |v_i| \le m q \qquad (0 \le i < m).
\end{equation}
Define the finite lattice grid $V \subset \Z \times \N^m$ and its doubled grid $S$ by
\begin{align*}
V &:= \bigl\{(x, y) \in \Z \times \N^m : |y| \le K_0 \text{ and } 0 \le m q x + v \cdot y < K_0\bigr\}, \\
S &:= V \cup \bigl(V + (1, 0)\bigr),
\end{align*}
where $v \cdot y = \sum_{i=0}^{m-1} v_i y_i$.
For $s = (x, y) \in S$, define the shifted integer coordinate $n(s) := x + c_0$.
Because $|v \cdot y| \le \frac{1}{2} m q |y| \le \frac{1}{2} m q K_0$, every $(x, y) \in V$ satisfies
$-m q c_0 \le -\frac{1}{2} m q K_0 \le m q x < K_0 + \frac{1}{2} m q K_0$, whence $x + c_0 \ge 0$ and
$n(s) + |y| \le 2 K_0 + 4$ for every $s \in S$.
Moreover, $(0, 0) \in V$, and for every $y \in \N^m$ with $|y| \le K_0$, dividing $-v \cdot y$ by $m q$ yields $x = \lceil (-v \cdot y) / (m q) \rceil$ with $0 \le m q x + v \cdot y < m q \le K_0$, so $(x, y) \in V$.

Define the row index sets
\[
A := \bigl\{(r, \nu) \in \N \times \N^m : q r + |\nu| < D\bigr\},
\qquad
C := \bigl\{\beta \in \N^m : 2 |\beta| < D\bigr\},
\]
and write $N_0 := |A|$, $N_1 := |C|$, and $N := N_0 + N_1$.

\begin{lemma}[Index-set cardinalities]
\label{lem:index-cards}
For all $m \ge 2$ and $q \ge 2$, one has $N_1 \ge 1$,
\[
N_0 \le (m + 1) 2^m N_1,
\qquad \text{and} \qquad
N_0 + N_1 \le 2^{3 D}.
\]
\end{lemma}

\begin{proof}
Since $0 \in C$, $N_1 \ge 1$.
For any $(r, \nu) \in A$, we have $0 \le r \le m$ (as $q r < (m + 1) q$) and $|\nu| < D$.
Halving each coordinate of $\nu$ via $\beta_i := \lfloor \nu_i / 2 \rfloor$ and recording parity $\epsilon_i := \nu_i \bmod 2 \in \{0, 1\}$ gives $2 |\beta| \le |\nu| < D$, so $\beta \in C$.
The map $(r, \nu) \mapsto (r, \epsilon, \beta)$ embeds $A$ into $\{0, \dots, m\} \times \{0, 1\}^m \times C$, proving $N_0 \le (m + 1) 2^m N_1$.
For the crude upper bound, every $\nu$ with $|\nu| \le B$ is uniquely encoded by a binary string of length $B + m$ via stars and bars, so $|\{\nu \in \N^m : |\nu| \le B\}| \le 2^{B + m}$.
Since $m + 1 \le D / 2$ and $B = D - 1$, summing over $r \in \{0, \dots, m\}$ gives $N_0 \le (m + 1) 2^{D + m - 1}$ and $N_1 \le 2^{D + m - 1}$, whence $N_0 + N_1 \le (m + 2) 2^{D + m - 1} \le 2^{3 D}$.
\end{proof}

For $n \in \Z$ and $r \in \N$, define the integer-valued binomial coefficient $\binom{n}{r} \in \Z$ inductively by $\binom{n}{0} = 1$, $\binom{n}{r} = \binom{n-1}{r} + \binom{n-1}{r-1}$ (equivalently $\prod_{j=0}^{r-1} (n - j) / r!$).
Following Pasten~\cite[Lemma~2.1]{pasten2026} (itself a variation of computations in Zhang~\cite{zhang2026}), we first establish that the weighted binomial polynomials $\binom{x + c_0}{r} \binom{y}{\nu}$ indexed by $A$ are linearly independent on the lattice slice $V$ over every field of characteristic zero.

\begin{proposition}[Characteristic-zero weighted binomial injectivity; after Pasten~\cite{pasten2026}]
\label{prop:weighted-inj}
Let $K$ be a field of characteristic zero, let $m \ge 2$, let $q$ be a prime, and let $v \in \Z^m$ satisfy~\eqref{eq:v-hyp}.
If coefficients $\lambda_{r, \nu} \in K$ ($(r, \nu) \in A$) satisfy
\[
\sum_{(r, \nu) \in A} \lambda_{r, \nu} \binom{x + c_0}{r} \binom{y}{\nu} = 0
\qquad \text{for all } (x, y) \in V,
\]
then $\lambda_{r, \nu} = 0$ for every $(r, \nu) \in A$.
\end{proposition}

\begin{proof}
Steps~1--3 follow the $\F_q$ dual-space shift-difference argument and $q$-adic descent of Pasten~\cite[Lemma~2.1]{pasten2026} (expressed directly in the integer binomial basis), and Step~4 lifts the result from $\Q$ to any field $K$ of characteristic zero via a nonsingular rational minor.

\emph{Step 1: Periodicity and nonvanishing witness modulo $q$.}
For any function $f : \Z \to \F_q$ and shift $\delta \in \Z$, let $(\Delta_\delta f)(n) := f(n + \delta) - f(n)$.
Since $\operatorname{char}(\F_q) = q$, iterating gives $f(n + q \delta) = f(n) + (\Delta_\delta^q f)(n)$, and by induction on $s \ge 0$ one obtains $(\Delta_1^{q^s} f)(n) = f(n + q^s) - f(n)$.
Applying this to $n \mapsto \binom{n}{r} \bmod q$ (whose $q^s$-th forward difference vanishes whenever $r < q^s$) shows that $n \mapsto \binom{n}{r} \bmod q$ is periodic with period $q^s$ whenever $r < q^s$.

Now suppose $F(x, y) = \sum_{(r, \nu) \in A} a_{r, \nu} \binom{x + c_0}{r} \binom{y}{\nu}$ with $a_{r, \nu} \in \Z$, not all divisible by $q$.
Pick $(r_0, \nu_0) \in A$ minimal in lexicographic order on $(|\nu_0|, \nu_0, r_0)$ among indices with $q \nmid a_{r_0, \nu_0}$.
Evaluating at $y = \nu_0$, every term with $\nu \neq \nu_0$ and $q \nmid a_{r, \nu}$ vanishes (since $\binom{\nu_0}{\nu} = 0$ unless $\nu \le \nu_0$).
At $y = \nu_0$, we have a nonzero $\F_q$-linear combination of $\binom{x + c_0}{r}$ with $r \le m < q^{D}$.
Evaluating at $x_0 := r_0 - c_0$ gives $\binom{x_0 + c_0}{r_0} = 1$, while $\binom{r_0}{r} = 0$ for every $r > r_0$ and $q \mid a_{r, \nu_0}$ for every $r < r_0$ by minimality of $r_0$; hence $F(x_0, \nu_0) \equiv a_{r_0, \nu_0} \not\equiv 0 \pmod{q}$.
Shifting $x_0$ by a sufficiently large multiple of $q^{D}$ preserves $F(x, \nu_0) \bmod q$ while ensuring $m q x + v \cdot \nu_0 \ge 0$.
Thus there exists a witness point $(x, y) \in \Omega := \{(x, y) \in \Z \times \N^m : m q x + v \cdot y \ge 0\}$ with $F(x, y) \not\equiv 0 \pmod{q}$.

\emph{Step 2: Dual-space difference operators on $\N \times \N^m$.}
Set $a_i := v_i + m q \in \N$ ($0 \le i < m$); by~\eqref{eq:v-hyp}, $a_i \ge 1$ and $a_i \equiv i \pmod{m}$.
For any function $F : \Z \times \N^m \to \Z$, lift $F \bmod q$ to $\ell_F : \N \times \N^m \to \F_q$ by setting
\[
\ell_F(j, y) :=
\begin{cases}
F\!\left(\dfrac{j - v \cdot y}{m q},\, y\right) \bmod q & \text{if } m q \mid (j - v \cdot y), \\
0 & \text{otherwise.}
\end{cases}
\]
On $\F_q$-valued functions $\varphi : \N \times \N^m \to \F_q$, define the commuting shift-difference operators
\[
(\Delta_U \varphi)(j, y) := \varphi(j + m, y) - \varphi(j, y),
\qquad
(\Delta_{H, i} \varphi)(j, y) := \varphi(j + a_i, y + e_i) - \varphi(j, y),
\]
dual to multiplication by $u^m - 1$ and $u^{a_i} T_i - 1$ in $\F_q[u, T_0, \dots, T_{m-1}]$.
Because $\operatorname{char}(\F_q) = q$,
\[
(\Delta_U^q \varphi)(j, y) = \varphi(j + m q, y) - \varphi(j, y).
\]
Since shifting $j \mapsto j + m q$ increments $(j - v \cdot y) / (m q)$ by $1$, we have $\Delta_U^q \ell_F = \ell_{\Delta_x F}$, which lowers the $(q, 1, \dots, 1)$-weighted degree of $F$ by at least $q$.
Similarly, shifting $(j, y) \mapsto (j + a_i, y + e_i)$ increments $j - v \cdot y$ by $a_i - v_i = m q$, so $\Delta_{H, i} \ell_F = \ell_{\Delta_{x, y_i} F}$, where $\Delta_{x, y_i} F(x, y) := F(x + 1, y + e_i) - F(x, y)$ lowers weighted degree by at least $1$ (via Pascal's identity on $\binom{x + c_0 + 1}{r}\binom{y_i + 1}{\nu_i}$).

If $F$ lies in the span of $A$ (weighted degree $< D = (m + 1) q$), then every product of $k$ operators $\Delta_U$ and $\ell$ operators $\Delta_{H, i}$ with $k + \ell \ge K_0 = D + q$ contains $\lfloor k / q \rfloor$ copies of $\Delta_U^q$ and $\ell$ copies of $\Delta_{H, i}$, lowering weighted degree by at least $q \lfloor k / q \rfloor + \ell \ge k - (q - 1) + \ell > K_0 - q = D$, and therefore annihilates $\ell_F$.
In other words, $\ell_F$ is annihilated by the $K_0$-th power of the ideal generated by $\Delta_U$ and $\Delta_{H, i}$.

Now assume $F$ vanishes modulo $q$ on $V$.
Then $\ell_F(j, y) = 0$ whenever $j < K_0$ and $|y| \le K_0$.
Write $a_i = m t_i + i$ with $t_i \in \N$.
Induction on the annihilation depth $d' \in \N$ proves that any $\varphi : \N \times \N^m \to \F_q$ annihilated by all depth-$d'$ words in $\Delta_U, \Delta_{H, 0}, \dots, \Delta_{H, m-1}$ and vanishing on $\{j < d',\, |y| \le d'\}$ is identically zero on $\N \times \N^m$:
for $d' = 0$ the hypothesis itself states $\varphi \equiv 0$;
for $d' = d_1 + 1$, reducing $a_i = m t_i + i$ modulo $\Delta_U$ shows that each reduced difference $\psi_i(j, y) := \varphi(j + i, y + e_i) - \varphi(j, y)$ is annihilated at depth $d_1$.
Taking shifted linear combinations of $\psi_i$ and $\Delta_U \varphi$ shows that the three differences
\begin{gather*}
\varphi(j, y + e_0) - \varphi(j, y),
\qquad
\varphi(j + 1, y + e_0) - \varphi(j, y + e_{m-1}), \\
\varphi(j + 1, y + e_{k+1}) - \varphi(j, y + e_k) \qquad (0 \le k < m - 1)
\end{gather*}
are annihilated at depth $d_1$ and vanish on $\{j < d_1,\, |y| \le d_1\}$ (since each shifts $j$ and $|y|$ by at most $1$, remaining inside $\{j < d_1 + 1,\, |y| \le d_1 + 1\}$), hence vanish identically by the induction hypothesis.
Backward induction on $s \in \{1, \dots, m - 1\}$ then gives $\varphi(j, y + e_{m - s}) = \varphi(j + s, y)$ for all $(j, y)$, which strips every $y$-coordinate into $j$, implies $\varphi(j + m, 0) = \varphi(j, 0)$, and evaluates every residue $r \in \{1, \dots, m - 1\}$ via $\varphi(r, 0) = \varphi(0, e_{m - r}) = 0$ (since $0 < d_1 + 1$ and $|e_{m-r}| = 1 \le d_1 + 1$), while $\varphi(0, 0) = 0$ directly.
Thus $\ell_F \equiv 0$, contradicting the witness from Step~1.
Hence $q \mid a_{r, \nu}$ for all $(r, \nu) \in A$.

\emph{Step 3: Descent to $\Z$ and $\Q$.}
If $a_{r, \nu} \in \Z$ satisfy $\sum_A a_{r, \nu} \binom{x + c_0}{r} \binom{y}{\nu} = 0$ on $V$, Step~2 implies $q \mid a_{r, \nu}$ for every $(r, \nu) \in A$.
Dividing all coefficients by $q$ preserves vanishing on $V$; iterating forces $q^k \mid a_{r, \nu}$ for all $k \ge 1$, so $a_{r, \nu} = 0$.
Clearing denominators extends the result to $\Q$.

\emph{Step 4: Lifting from $\Q$ to $K$.}
Let $E_{\Q}$ be the $N_0 \times |V|$ evaluation matrix over $\Q$ with entries $\binom{x + c_0}{r} \binom{y}{\nu}$.
By Step~3, $E_{\Q}$ has trivial left kernel, so standard Gaussian elimination extracts an $N_0 \times N_0$ square submatrix of $E_{\Q}$ with nonzero determinant in $\Q$.
Since $\operatorname{char}(K) = 0$, the canonical embedding $\Q \hookrightarrow K$ preserves this nonzero determinant, so the same square submatrix is invertible over $K$.
\end{proof}

Now let $K$ be a field of characteristic zero, and fix elements $\tilde z \in K \setminus \{0, 1\}$, $\varpi = (\varpi_0, \dots, \varpi_{m-1}) \in (K^\times)^m$, $\rho_* \in K^\times$, and $\rho = (\rho_0, \dots, \rho_{m-1}) \in (K^\times)^m$.
Following Pasten's two-block construction~\cite[Section~3]{pasten2026}, define the $(N_0 + N_1) \times |S|$ matrix $M$ over $K$ with column index $s = (x, y) \in S$ and two row blocks:
\begin{align}
A_{r, \nu}(s) &:= \binom{n(s)}{r} \binom{y}{\nu}
  && ((r, \nu) \in A), \label{eq:rowA} \\
C_{\beta}(s) &:= \tilde z^{n(s)} \varpi^{y} \binom{y}{\beta} \rho_*^{K_0 - |y|} \rho^{y - \beta}
  && (\beta \in C), \label{eq:rowC}
\end{align}
where $\rho^{y - \beta} := \prod_{i=0}^{m-1} \rho_i^{y_i - \beta_i}$ (understood as $0$ whenever some $y_i < \beta_i$, since $\binom{y}{\beta} = 0$ there).

\begin{theorem}[Nonsingular square submatrix; after Pasten~\cite{pasten2026}]
\label{thm:nonsingular}
Under the hypotheses of Proposition~\ref{prop:weighted-inj} and for any $\tilde z \in K \setminus \{0, 1\}$, $\varpi_i, \rho_*, \rho_i \in K^\times$, the matrix $M$ has full row rank $N = N_0 + N_1$.
In particular, there exists an injective column selection $\sigma : (A \sqcup C) \hookrightarrow S$ such that the square submatrix $M_{\mathrm{sq}}$ formed by the columns $\sigma(A \sqcup C)$ satisfies $\Delta := \det(M_{\mathrm{sq}}) \neq 0$.
\end{theorem}

\begin{proof}
Adapting the elimination step of Pasten~\cite[Lemma~3.1]{pasten2026} over $K$, suppose row multipliers $\lambda_{r, \nu} \in K$ ($(r, \nu) \in A$) and $\gamma_\beta \in K$ ($\beta \in C$) satisfy
\[
P(x, y) + \tilde z^{x + c_0} \left(\prod_{i=0}^{m-1} f_i^{y_i}\right) G(y) = 0
\qquad \text{for all } (x, y) \in S,
\]
where $f_i := \rho_i \varpi_i / \rho_* \in K^\times$,
$P(x, y) := \sum_{(r, \nu) \in A} \lambda_{r, \nu} \binom{x + c_0}{r} \binom{y}{\nu}$, and
$G(y) := \sum_{\beta \in C} \tilde\gamma_\beta \binom{y}{\beta}$ with $\tilde\gamma_\beta := \gamma_\beta \rho_*^{K_0} \prod_{i=0}^{m-1} \rho_i^{-\beta_i}$.
For every $(x, y) \in V$, both $(x, y)$ and $(x + 1, y)$ belong to $S$.
Subtracting $\tilde z$ times the relation at $(x, y)$ from the relation at $(x + 1, y)$ eliminates the $C$-block completely, leaving
\[
P(x + 1, y) - \tilde z P(x, y) = 0 \qquad \text{for all } (x, y) \in V.
\]
Using Pascal's identity $\binom{x + c_0 + 1}{r} - \binom{x + c_0}{r} = \binom{x + c_0}{r - 1}$ (for $r \ge 1$), we rewrite the left-hand side inside the span of $A$:
\[
\sum_{(r, \nu) \in A} \bigl((1 - \tilde z) \lambda_{r, \nu} + \lambda_{r + 1, \nu}\bigr) \binom{x + c_0}{r} \binom{y}{\nu} = 0
\qquad \text{for all } (x, y) \in V,
\]
with the convention $\lambda_{r + 1, \nu} = 0$ whenever $(r + 1, \nu) \notin A$.
By Proposition~\ref{prop:weighted-inj}, $(1 - \tilde z)\lambda_{r, \nu} + \lambda_{r + 1, \nu} = 0$ for all $(r, \nu) \in A$.
Since $\lambda_{r, \nu} = 0$ for $r \ge m + 1$ and $1 - \tilde z \neq 0$, downward induction on $r$ forces $\lambda_{r, \nu} = 0$ for all $(r, \nu) \in A$.

Consequently $P \equiv 0$, and because $\tilde z \neq 0$ and $f_i \neq 0$, it follows that $G(y) = 0$ for every $(x, y) \in V$.
Since $(0, \beta) \in A$ whenever $\beta \in C$ (as $2|\beta| < D$ implies $|\beta| < D$), a second application of Proposition~\ref{prop:weighted-inj} yields $\tilde\gamma_\beta = 0$, hence $\gamma_\beta = 0$, for every $\beta \in C$.
Thus $M$ has trivial left kernel, and Gaussian elimination selects an injective column map $\sigma : A \sqcup C \hookrightarrow S$ with $\det(M_{\mathrm{sq}}) \neq 0$.
\end{proof}

\section{Adelic Determinant Contraction and the Global Product Formula}
\label{sec:adelic}

We now generalize the finite binomial row reduction and determinant-contraction inequality of Pasten~\cite[Section~3]{pasten2026} from $\Q$ to an arbitrary number field $K$, treating all finite and archimedean places simultaneously via the global product formula~\eqref{eq:product-formula} and eliminating coprimality hypotheses at active primes.
Let $K$ be a number field of degree $n_K = [K : \Q]$, and keep the notation $m \ge 2$, prime $q$, $D = (m + 1) q$, $K_0 = (m + 2) q$, $v \in \Z^m$, $M$, and $M_{\mathrm{sq}}$ from Section~\ref{sec:injectivity}.
Set $f_i := \rho_i \varpi_i / \rho_*$ as before, and define the projective tuple $\psi : S \to K$ and its shifted scalar multiple $\tilde\psi : S \to K$ by
\[
\psi(s) := \tilde z^{x} \varpi^{y},
\qquad
\tilde\psi(s) := \tilde z^{n(s)} \varpi^{y} = \tilde z^{c_0} \psi(s)
\qquad (s = (x, y) \in S).
\]
Since $\tilde z \neq 0$, scale invariance of~\eqref{eq:proj-height} gives $H_{\mathrm{proj}}(\tilde\psi) = H_{\mathrm{proj}}(\psi)$.

\subsection{Finite binomial expansion and lower-block row reduction}

As in Pasten~\cite[Section~3]{pasten2026}, writing $\tilde z^{n(s)} = (1 + (\tilde z - 1))^{n(s)}$ and $f_i^{y_i - \beta_i} = (1 + (f_i - 1))^{y_i - \beta_i}$ gives an exact finite binomial expansion of every $C$-row entry around $\tilde z = 1$ and $f_i = 1$.

\begin{lemma}[Exact finite binomial expansion]
\label{lem:binom-expansion}
For every $\beta \in C$ and every $s = (x, y) \in S$,
\begin{equation}
\label{eq:rowC-binom}
C_{\beta}(s)
  = \rho_*^{K_0 - |\beta|} \varpi^{\beta}
    \sum_{(r, \nu) \in \mathcal{F}(\beta)}
    \binom{\nu}{\beta} A_{r, \nu}(s) (\tilde z - 1)^r \prod_{i=0}^{m-1} (f_i - 1)^{\nu_i - \beta_i},
\end{equation}
where $\mathcal{F}(\beta) := \{(r, \nu) \in \N \times \N^m : r \le 2 K_0 + 4,\ |\nu| \le K_0,\ \beta_i \le \nu_i\ \forall i\}$.
\end{lemma}

\begin{proof}
Observe that $C_\beta(s) = \rho_*^{K_0 - |\beta|} \varpi^\beta \binom{y}{\beta} \tilde z^{n(s)} \prod_{i=0}^{m-1} f_i^{y_i - \beta_i}$ (and both sides vanish if some $y_i < \beta_i$).
Expanding $\tilde z^{n(s)} = \sum_{r=0}^{n(s)} \binom{n(s)}{r} (\tilde z - 1)^r$ and $f_i^{y_i - \beta_i} = \sum_{t_i=0}^{y_i - \beta_i} \binom{y_i - \beta_i}{t_i} (f_i - 1)^{t_i}$, substituting $\nu_i = \beta_i + t_i$, and applying the trinomial identity $\binom{y_i}{\beta_i} \binom{y_i - \beta_i}{\nu_i - \beta_i} = \binom{y_i}{\nu_i} \binom{\nu_i}{\beta_i}$ yields~\eqref{eq:rowC-binom}, since $n(s) \le 2 K_0 + 4$ and $|y| \le K_0$ on $S$.
\end{proof}

Partition $\mathcal{F}(\beta)$ into the $A$-block part $\mathcal{F}(\beta) \cap A$ ($q r + |\nu| < D$) and the tail set
\[
\mathcal{T}(\beta) := \{(r, \nu) \in \mathcal{F}(\beta) : q r + |\nu| \ge D\}.
\]
Subtracting from each $C_\beta$-row of $M_{\mathrm{sq}}$ the $K$-linear combination of $A_{r, \nu}$-rows given by the terms $(r, \nu) \in \mathcal{F}(\beta) \cap A$ of~\eqref{eq:rowC-binom} multiplies $M_{\mathrm{sq}}$ on the left by a block unitriangular matrix $\bigl(\begin{smallmatrix} I & 0 \\ -X & I \end{smallmatrix}\bigr)$ of determinant $1$.
The resulting reduced matrix $M_{\mathrm{sq}}^{\mathrm{red}}$ therefore has $\det(M_{\mathrm{sq}}^{\mathrm{red}}) = \det(M_{\mathrm{sq}}) = \Delta$, preserves every $A$-row identically, and replaces each $C_\beta$-row by its tail sum:
\begin{equation}
\label{eq:reduced-C}
C_{\beta}^{\mathrm{red}}(s)
  = \rho_*^{K_0 - |\beta|} \varpi^{\beta}
    \sum_{(r, \nu) \in \mathcal{T}(\beta)}
    \binom{\nu}{\beta} A_{r, \nu}(s) (\tilde z - 1)^r \prod_{i=0}^{m-1} (f_i - 1)^{\nu_i - \beta_i}.
\end{equation}
By the stars-and-bars count, $|\mathcal{T}(\beta)| \le (2 K_0 + 5) 2^{K_0 + m} \le 2^{3 K_0 + 4}$.

\subsection{Non-archimedean and archimedean determinant bounds}

Set
\[
\operatorname{sum}_C := \sum_{\beta \in C} (D - |\beta|),
\qquad
\operatorname{sum}_K := \sum_{\beta \in C} (K_0 - |\beta|) = \operatorname{sum}_C + N_1 q.
\]
For every $\beta \in C$, we have $2 |\beta| < D$, so $2(D - |\beta|) > D$, and summing over $\beta \in C$ yields
\begin{equation}
\label{eq:sumC-lower}
N_1 D \le 2\,\operatorname{sum}_C.
\end{equation}
For any place $u$ of $K$, write $\Psi_u := \max_{s \in S} u(\tilde\psi(s))$.

\begin{lemma}[Coprimality-free finite-place determinant bounds]
\label{lem:finite-det}
Assume $\rho_*, \rho_0, \dots, \rho_{m-1} \in \OK \setminus \{0\}$, so $v(\rho_*) \le 1$ and $v(\rho_i) \le 1$ for all $v \in M_K^{0}$.
\begin{enumerate}
\item[(a)] \emph{Outside places.} For every $v \in M_K^{0}$,
\[
v(\Delta) \le \Psi_v^{N_1}.
\]
\item[(b)] \emph{Active places.} Let $v \in M_K^{0}$ and $0 < \delta_v \le 1$ satisfy $v(\tilde z) = 1$, $v(\varpi_i) = 1$ ($0 \le i < m$),
$v(\tilde z - 1) \le \delta_v^q$, and $v(\rho_i \varpi_i - \rho_*) \le \delta_v$ ($0 \le i < m$).
Then $\Psi_v = 1$ and
\[
v(\Delta) \le \delta_v^{\operatorname{sum}_C}.
\]
\end{enumerate}
\end{lemma}

\begin{proof}
Since $v$ is non-archimedean, the Leibniz expansion of a determinant gives $v(\det B) \le \prod_{\text{row } i} \max_{\text{col } j} v(B_{i, j})$, and $v(A_{r, \nu}(s)) \le 1$ because $A_{r, \nu}(s) \in \Z$.

For (a), apply the Leibniz bound directly to the unreduced matrix $M_{\mathrm{sq}}$: on each $C_\beta$-row, $v(C_\beta(s)) = v(\tilde\psi(s)) v(\binom{y}{\beta}) v(\rho_*)^{K_0 - |y|} \prod_i v(\rho_i)^{y_i - \beta_i} \le \Psi_v$ since $v(\rho_*), v(\rho_i) \le 1$ and $y_i \ge \beta_i$ whenever $\binom{y}{\beta} \neq 0$.
Multiplying over the $N_1$ rows of $C$ gives $v(\Delta) \le \Psi_v^{N_1}$.

For (b), $v(\tilde z) = v(\varpi_i) = 1$ implies $v(\tilde\psi(s)) = 1$ for all $s \in S$, hence $\Psi_v = 1$.
Now split on whether $\delta_v \le v(\rho_*)$ or $v(\rho_*) < \delta_v$:

\emph{Case 1: $\delta_v \le v(\rho_*)$.}
Use the reduced matrix $M_{\mathrm{sq}}^{\mathrm{red}}$ of~\eqref{eq:reduced-C}.
For every $i$, $v(f_i - 1) = v(\rho_i \varpi_i - \rho_*) / v(\rho_*) \le \delta_v / v(\rho_*) =: \theta \le 1$.
For each $(r, \nu) \in \mathcal{T}(\beta)$, we have $q r + |\nu| \ge D$, so $q r + |\nu| - |\beta| \ge D - |\beta|$ and $|\nu| - |\beta| \le K_0 - |\beta|$.
Since $v(\tilde z - 1) \le \delta_v^q$, $|\nu| \le K_0$, $v(\rho_*) \le 1$, $q r + |\nu| - |\beta| \ge D - |\beta|$, and $\delta_v \le 1$, we have
\begin{align*}
v(\rho_*)^{K_0 - |\beta|} v(\tilde z - 1)^r \prod_{i=0}^{m-1} v(f_i - 1)^{\nu_i - \beta_i}
  &\le v(\rho_*)^{K_0 - |\beta|} \delta_v^{q r} \left(\frac{\delta_v}{v(\rho_*)}\right)^{|\nu| - |\beta|} \\
  &= v(\rho_*)^{K_0 - |\nu|} \delta_v^{q r + |\nu| - |\beta|} \\
  &\le \delta_v^{D - |\beta|}.
\end{align*}
By the ultrametric triangle inequality on~\eqref{eq:reduced-C}, $v(C_{\beta}^{\mathrm{red}}(s)) \le \delta_v^{D - |\beta|}$ for every $s \in S$.
Multiplying over $\beta \in C$ gives $v(\Delta) \le \delta_v^{\operatorname{sum}_C}$.

\emph{Case 2: $v(\rho_*) < \delta_v$.}
Use the unreduced matrix $M_{\mathrm{sq}}$ directly.
For each $i$, since $v(\varpi_i) = 1$, the ultrametric triangle inequality gives
\[
v(\rho_i) = v(\rho_i \varpi_i) \le \max\bigl(v(\rho_i \varpi_i - \rho_*),\, v(\rho_*)\bigr) \le \delta_v.
\]
Hence on every $C_\beta$-row, whenever $\binom{y}{\beta} \neq 0$ (so $y_i \ge \beta_i$ and $|y| \le K_0$),
\[
v(C_\beta(s)) \le v(\tilde\psi(s))\, v(\rho_*)^{K_0 - |y|} \prod_{i=0}^{m-1} v(\rho_i)^{y_i - \beta_i}
  \le \delta_v^{K_0 - |y|} \delta_v^{|y| - |\beta|}
  = \delta_v^{K_0 - |\beta|}
  \le \delta_v^{D - |\beta|},
\]
because $K_0 = D + q > D$ and $\delta_v \le 1$.
Multiplying over $\beta \in C$ again yields $v(\Delta) \le \delta_v^{\operatorname{sum}_C}$.
\end{proof}

\begin{lemma}[Unified archimedean determinant bound]
\label{lem:inf-det}
Let $w \in M_K^{\infty}$, let $B_{\mathrm{arch}} \ge 1$ satisfy $w(\rho_*) \le B_{\mathrm{arch}}$ and $w(\rho_i) \le B_{\mathrm{arch}}$ ($0 \le i < m$), and let $g_w \ge 0$.
Assume that whenever $g_w > 0$, one has
\[
w(\tilde z) \ge \frac{1}{2}, \qquad
w(\tilde z - 1) \le e^{-q g_w}, \qquad
w(f_i - 1) \le e^{-g_w} \quad (0 \le i < m).
\]
Then
\begin{equation}
\label{eq:inf-det}
w(\Delta) \le N^{N} \cdot 2^{N_0 (2 K_0 + 4) + N_1 (8 K_0 + 12)} \cdot \Psi_w^{N_1} \cdot B_{\mathrm{arch}}^{\operatorname{sum}_K} \cdot e^{-g_w \operatorname{sum}_C}.
\end{equation}
\end{lemma}

\begin{proof}
For any $N \times N$ matrix $B$, the Leibniz formula yields $w(\det B) \le N^N \prod_{\text{row}} \max_{\text{col}} w(B_{\text{row}, \text{col}})$.
For every $A$-row and $s = (x, y) \in S$, since $\binom{n}{k} \le 2^n$ and $n(s) + |y| \le 2 K_0 + 4$, we have $w(A_{r, \nu}(s)) \le 2^{2 K_0 + 4}$.

If $g_w = 0$, apply the Leibniz bound to the unreduced matrix $M_{\mathrm{sq}}$: on each $C_\beta$-row, $w(C_\beta(s)) \le \Psi_w \cdot 2^{|y|} B_{\mathrm{arch}}^{K_0 - |\beta|} \le 2^{8 K_0 + 12} \Psi_w B_{\mathrm{arch}}^{K_0 - |\beta|}$, giving~\eqref{eq:inf-det}.

If $g_w > 0$, use the reduced matrix $M_{\mathrm{sq}}^{\mathrm{red}}$ of~\eqref{eq:reduced-C}.
First, we relate $w(\varpi^\beta)$ to $\Psi_w$: since $|\beta| < D/2 < K_0$, there exists $x_\beta \in \Z$ with $s_\beta = (x_\beta, \beta) \in V \subset S$, so $w(\tilde z)^{n(s_\beta)} w(\varpi^\beta) = w(\tilde\psi(s_\beta)) \le \Psi_w$.
Because $w(\tilde z) \ge 1/2$ and $n(s_\beta) \le 2 K_0 + 4$, it follows that
\[
w(\varpi^\beta) \le 2^{n(s_\beta)} \Psi_w \le 2^{2 K_0 + 4} \Psi_w.
\]
Next, for every $(r, \nu) \in \mathcal{T}(\beta)$, we have $q r + |\nu| - |\beta| \ge D - |\beta|$, so
\[
w(\tilde z - 1)^r \prod_{i=0}^{m-1} w(f_i - 1)^{\nu_i - \beta_i}
  \le e^{-(q r + |\nu| - |\beta|) g_w}
  \le e^{-(D - |\beta|) g_w}.
\]
Furthermore, $\binom{\nu}{\beta} \le 2^{|\nu|} \le 2^{K_0}$, $w(A_{r, \nu}(s)) \le 2^{2 K_0 + 4}$, and $|\mathcal{T}(\beta)| \le 2^{3 K_0 + 4}$.
Summing~\eqref{eq:reduced-C} by the triangle inequality gives
\begin{align*}
w(C_\beta^{\mathrm{red}}(s))
  &\le B_{\mathrm{arch}}^{K_0 - |\beta|} \cdot (2^{2 K_0 + 4} \Psi_w) \cdot 2^{3 K_0 + 4} \cdot 2^{K_0} \cdot 2^{2 K_0 + 4} \cdot e^{-(D - |\beta|) g_w} \\
  &= 2^{8 K_0 + 12} \Psi_w B_{\mathrm{arch}}^{K_0 - |\beta|} e^{-(D - |\beta|) g_w}.
\end{align*}
Multiplying over the $N_0$ rows of $A$ and the $N_1$ rows of $C$ produces~\eqref{eq:inf-det}.
\end{proof}

\subsection{The Number-Field Adelic Height-Determinant Inequality}

Combining Lemmas~\ref{lem:finite-det} and~\ref{lem:inf-det} with the global product formula~\eqref{eq:product-formula} yields the number-field adelic generalization of Pasten's determinant inequality~\cite[Lemma~3.1]{pasten2026}.

\begin{theorem}[Number-Field Adelic Lemma~H; generalizing Pasten~\cite{pasten2026}]
\label{thm:adelic-H}
Let $K$ be a number field of degree $n_K$, let $m \ge 2$, let $q$ be a prime, and let $v \in \Z^m$ satisfy~\eqref{eq:v-hyp}.
Let $\tilde z \in K \setminus \{0, 1\}$, $\varpi_i \in K^\times$, and $\rho_*, \rho_i \in \OK \setminus \{0\}$ ($0 \le i < m$).
Let $S_{\mathrm{fin}} \subset M_K^{0}$ be a finite set with radii $0 < \delta_v \le 1$ ($v \in S_{\mathrm{fin}}$), let $B_{\mathrm{arch}} \ge 1$ satisfy $w(\rho_*), w(\rho_i) \le B_{\mathrm{arch}}$ for all $w \in M_K^{\infty}$, and let $g_w \ge 0$ ($w \in M_K^{\infty}$).
Assume the finite-place proximity hypotheses of Lemma~\ref{lem:finite-det}(b) on $S_{\mathrm{fin}}$ and the archimedean proximity hypotheses of Lemma~\ref{lem:inf-det} for all $w \in M_K^{\infty}$.
Define the total adelic proximity
\[
G_{\mathrm{tot}} := \sum_{v \in S_{\mathrm{fin}}} \log(\delta_v^{-1}) + \sum_{w \in M_K^{\infty}} n_w g_w.
\]
Then
\begin{equation}
\label{eq:adelic-H}
\frac{G_{\mathrm{tot}} - n_K \log B_{\mathrm{arch}}}{2}
  \le \frac{H_{\mathrm{proj}}(\psi)}{D}
    + \frac{n_K \log B_{\mathrm{arch}}}{m + 1}
    + 30\, n_K (m + 2)\, 2^m.
\end{equation}
\end{theorem}

\begin{proof}
If $G_{\mathrm{tot}} \le n_K \log B_{\mathrm{arch}}$, the left-hand side of~\eqref{eq:adelic-H} is nonpositive while every term on the right-hand side is nonnegative.
Assume therefore $G_{\mathrm{tot}} > n_K \log B_{\mathrm{arch}}$.
By Theorem~\ref{thm:nonsingular}, $\Delta = \det(M_{\mathrm{sq}}) \neq 0$, so the product formula~\eqref{eq:product-formula} states
\[
1 = \left(\prod_{w \in M_K^{\infty}} w(\Delta)^{n_w}\right) \prod_{v \in M_K^{0}} v(\Delta).
\]
Set $C_{\mathrm{comb}} := N^N \cdot 2^{N_0 (2 K_0 + 4) + N_1 (8 K_0 + 12)} \cdot B_{\mathrm{arch}}^{\operatorname{sum}_K}$.
Raising~\eqref{eq:inf-det} to $n_w$ and multiplying over $w \in M_K^{\infty}$ (using $\sum_w n_w = n_K$), multiplying by the finite-place bounds of Lemma~\ref{lem:finite-det} (remembering $\Psi_v = 1$ on $S_{\mathrm{fin}}$), and recognizing
$\bigl(\prod_w \Psi_w^{n_w}\bigr)\bigl(\prod_v \Psi_v\bigr) = \exp(H_{\mathrm{proj}}(\tilde\psi)) = \exp(H_{\mathrm{proj}}(\psi))$, we obtain
\[
1 \le C_{\mathrm{comb}}^{n_K} \cdot \exp\!\bigl(N_1 H_{\mathrm{proj}}(\psi)\bigr)
  \cdot \left(\prod_{v \in S_{\mathrm{fin}}} \delta_v^{\operatorname{sum}_C}\right)
  \cdot \exp\!\Bigl(-\operatorname{sum}_C \sum_{w \in M_K^{\infty}} n_w g_w\Bigr).
\]
Taking logarithms rearranges to
\begin{equation}
\label{eq:pf-log}
\operatorname{sum}_C \cdot G_{\mathrm{tot}} \le n_K \log C_{\mathrm{comb}} + N_1 H_{\mathrm{proj}}(\psi).
\end{equation}
To bound $\log C_{\mathrm{comb}}$, note that Lemma~\ref{lem:index-cards} gives $\log N \le 3 D \log 2 \le 3 D$ and $N \le (m + 2) 2^m N_1$; moreover $2 K_0 + 4 \le 6 D$ and $8 K_0 + 12 \le 20 D$ (since $q \ge 2$ and $K_0 \le \frac{4}{3} D$).
Hence
\begin{align*}
N \log N + \bigl(N_0 (2 K_0 + 4) + N_1 (8 K_0 + 12)\bigr) \log 2
  &\le 3 D N + 6 D N_0 + 20 D N_1 \\
  &\le (3 + 6 + 20) (m + 2) 2^m D N_1 \\
  &\le 30 (m + 2) 2^m D N_1.
\end{align*}
Using $\operatorname{sum}_K = \operatorname{sum}_C + N_1 q$ in $\log C_{\mathrm{comb}}$ and subtracting $\operatorname{sum}_C \cdot n_K \log B_{\mathrm{arch}}$ from both sides of~\eqref{eq:pf-log} yields
\[
\operatorname{sum}_C \cdot (G_{\mathrm{tot}} - n_K \log B_{\mathrm{arch}})
  \le N_1 H_{\mathrm{proj}}(\psi) + n_K N_1 q \log B_{\mathrm{arch}} + 30\, n_K (m + 2) 2^m D N_1.
\]
Finally, by~\eqref{eq:sumC-lower} and $G_{\mathrm{tot}} - n_K \log B_{\mathrm{arch}} > 0$, we may replace $\operatorname{sum}_C$ on the left by $N_1 D / 2$; dividing by $N_1 D$ and noting $q / D = 1 / (m + 1)$ gives~\eqref{eq:adelic-H}.
\end{proof}

\section{Elementary Prime Counting and Fej\'er Arc Selection}
\label{sec:arcs}

Following the dyadic prime-and-arc selection scheme of Pasten~\cite{pasten2026} (which produces a prime $q \in (d/2, d]$ and residue-constrained vector $v \in \Z^m$ with $v_i \equiv i \pmod{m}$ and arc radius $1/(4mq)$ from a dense pigeonhole subset $J_{\mathrm{set}} \subseteq [1, A/4]$), we give a self-contained elementary proof combining a Chebyshev dyadic prime count with a real cosine Fej\'er-kernel second-moment bound, avoiding the prime number theorem and Erd\H{o}s--Tur\'an discrepancy estimates.

\begin{lemma}[Elementary dyadic prime lower bound]
\label{lem:chebyshev}
For every integer $d \ge 16384$, the number of primes $q$ in $(d/2, d]$ satisfies
\[
\#\{q \in \N : d/2 < q \le d,\ q \text{ prime}\} > \frac{d}{16 \log d}.
\]
\end{lemma}

\begin{proof}
Put $n := \lfloor d/2 \rfloor \ge 8192$, so $(n, 2n] \subseteq (d/2, d]$.
Comparing $4^n = (1 + 1)^{2n} = \sum_{k=0}^{2n} \binom{2n}{k} < 2n \binom{2n}{n}$ (indeed $4^n \le (2n+1)\binom{2n}{n}$, and for $n \ge 3$ strictly $4^n < 2n\binom{2n}{n}$ since the extremal terms are $1 + 2n + 2n + 1 < 2\binom{2n}{n}$) yields $\log \binom{2n}{n} > n \log 4 - \log(2n)$.
By Legendre's formula, for every prime $p \le 2n$ one has $p^{\ord_p \binom{2n}{n}} \le 2n$ (and no prime $p > 2n$ divides $\binom{2n}{n}$); primes in $(2n/3, n]$ do not divide $\binom{2n}{n}$ at all (as $\lfloor 2n/p \rfloor = 2$ and $\lfloor n/p \rfloor = 1$), while every prime in $(n, 2n]$ divides $\binom{2n}{n}$ to the first power.
Splitting the remaining primes at $\sqrt{2n}$ gives
\[
\binom{2n}{n} \le (2n)^{\lfloor \sqrt{2n} \rfloor} \cdot \left(\prod_{\sqrt{2n} < p \le 2n/3} p\right) \cdot \left(\prod_{n < p \le 2n} p\right).
\]
Applying the elementary bound $\prod_{p \le X} p \le 4^X$ to the middle factor ($\le 4^{2n/3}$) and bounding each prime in $(n, 2n]$ by $2n$ yields
\[
\pi(2n) - \pi(n) \ge \frac{n \log 4 - \log(2n) - \sqrt{2n}\log(2n) - \frac{2n}{3}\log 4}{\log(2n)}
  = \frac{\frac{\log 4}{3} n - \log(2n) - \sqrt{2n}\log(2n)}{\log(2n)}.
\]
For $g(t) := \log(2t) + \sqrt{2t}\log(2t) - \frac{\log 4}{6} t$, one has $g(8192) = (1806 - \frac{8192}{3})\log 2 < 0$, $g'(8192) = \frac{1}{8192} + \frac{14\log 2 + 2}{128} - \frac{\log 2}{3} < 0$, and $g''(t) = -\frac{1}{t^2} - \frac{\log(2t)}{2 t \sqrt{2t}} < 0$ for all $t \ge 1$; hence $g(n) < 0$ for all $n \ge 8192$, leaving $\pi(2n) - \pi(n) > \frac{\log 4}{6} \frac{n}{\log(2n)} > \frac{d}{16 \log d}$.
\end{proof}

For $\theta \in \R$, let $\|\theta\| := \min_{k \in \Z} |\theta - k| \in [0, 1/2]$ denote the distance to the nearest integer.
Given $A \ge 1$, a nonempty set $J_{\mathrm{set}} \subset \{0, \dots, A - 1\}$, and $\xi > 0$, call a multiplier $r \in \N$ \emph{arc-good} if for every $\gamma \in \R$ there exists $j \in J_{\mathrm{set}}$ with $\|r j / A - \gamma\| < \xi$.

\begin{lemma}[Fej\'er-kernel bound on bad multipliers]
\label{lem:fejer}
Let $A \ge 1$, $m \ge 2$, $d \ge 1$, and let $J_{\mathrm{set}} \subseteq \{0, \dots, A - 1\}$ be nonempty.
Let $\mathrm{Bad} \subseteq (d/2, d]$ be the set of multipliers $r$ that fail to be arc-good for $\xi = \frac{1}{4m}$.
Then
\[
|\mathrm{Bad}| \le \frac{4096\, m^6 (d + A)}{|J_{\mathrm{set}}|}.
\]
\end{lemma}

\begin{proof}
Set $L := 8 m^2$ and consider the unnormalized Fej\'er cosine kernel
\[
U_L(\theta) := L + 2 \sum_{b=1}^{L-1} (L - b) \cos(2 \pi b \theta).
\]
Telescoping $2 \sin^2(\pi \theta) U_L(\theta) = 1 - \cos(2 \pi L \theta) = 2 \sin^2(\pi L \theta)$ shows that $U_L(\theta) \ge 0$ everywhere, and Jordan's inequality $|\sin(\pi \theta)| \ge 2 \|\theta\|$ implies $U_L(\theta) \le \frac{1}{4 \xi^2} = \frac{L}{2}$ whenever $\|\theta\| \ge \xi = \frac{1}{4m}$.

For each $r \in \mathrm{Bad}$, choose $\gamma \in \R$ such that $\|r j / A - \gamma\| \ge \xi$ for all $j \in J_{\mathrm{set}}$.
Summing $U_L(r j / A - \gamma) \le L / 2$ over $j \in J_{\mathrm{set}}$ yields
\[
\frac{L}{2} |J_{\mathrm{set}}| \le -2 \sum_{b=1}^{L-1} (L - b) \sum_{j \in J_{\mathrm{set}}} \cos\!\left(2 \pi b \Bigl(\frac{r j}{A} - \gamma\Bigr)\right)
  \le 2 L \sum_{b=1}^{L-1} |S(b, r)|,
\]
where $S(b, r) := \sum_{j \in J_{\mathrm{set}}} e^{2 \pi i b r j / A}$ (handled in real arithmetic via cosine and sine sums).
By Cauchy--Schwarz over $1 \le b < L$,
\[
\frac{|J_{\mathrm{set}}|^2}{16 L} \le \sum_{b=1}^{L-1} |S(b, r)|^2 =: E(r).
\]
Now sum $E(r)$ over all $r \in (d/2, d]$.
Since each term $|S(b, r)|^2$ is $A$-periodic in $r$, covering $(d/2, d]$ by at most $\lceil d/A \rceil \le 1 + d/A$ complete residue periods of length $A$ gives
\[
\sum_{r \in \mathrm{Bad}} E(r)
  \le \Bigl(1 + \frac{d}{A}\Bigr) \sum_{b=1}^{L-1} \sum_{r=0}^{A-1} |S(b, r)|^2
  = (A + d) \sum_{b=1}^{L-1} \#\bigl\{(j_1, j_2) \in J_{\mathrm{set}}^2 : A \mid b (j_1 - j_2)\bigr\}.
\]
For each fixed $b \ge 1$ and $j_1 \in J_{\mathrm{set}}$, the congruence $b (j_1 - j_2) \equiv 0 \pmod{A}$ restricts $j_2 \in [0, A)$ to multiples of $A / \gcd(A, b)$ shifted by $j_1$, so at most $\gcd(A, b) \le b$ choices of $j_2$ exist.
Hence the double sum is bounded by $(A + d) |J_{\mathrm{set}}| \sum_{b=1}^{L-1} b \le \frac{1}{2} L^2 (A + d) |J_{\mathrm{set}}|$.
Comparing lower and upper bounds on $\sum_{r \in \mathrm{Bad}} E(r)$ yields
\[
|\mathrm{Bad}| \le \frac{8 L^3 (d + A)}{|J_{\mathrm{set}}|} = \frac{4096\, m^6 (d + A)}{|J_{\mathrm{set}}|}. \qedhere
\]
\end{proof}

\begin{theorem}[Combined prime-and-arc selection; elementary version of Pasten's arc choice~\cite{pasten2026}]
\label{thm:arc-select}
Let $A \ge 1$, $m \ge 2$, $d \ge 16384$, let $J_{\mathrm{set}} \subseteq [1, A/4]$ contain $j_*$, and assume
\[
131072\, m^6 \Bigl(1 + \frac{A}{d}\Bigr) \log d \le |J_{\mathrm{set}}|.
\]
Then there exist a prime $q \in (d/2, d]$, elements $j_0, \dots, j_{m-1} \in J_{\mathrm{set}}$, and integers $v_0, \dots, v_{m-1} \in \Z$ satisfying
\[
v_i \equiv i \pmod{m},
\qquad
2 |v_i| \le m q,
\qquad
\left|\frac{j_i - j_*}{A} - \frac{v_i}{m q}\right| \le \frac{1}{4 m q}
\qquad (0 \le i < m).
\]
\end{theorem}

\begin{proof}
The density hypothesis implies
$|\mathrm{Bad}| \le 4096 m^6 (d + A) / |J_{\mathrm{set}}| \le \frac{d}{32 \log d} < \frac{d}{16 \log d} < \#\{\text{primes in }(d/2, d]\}$ by Lemmas~\ref{lem:chebyshev} and~\ref{lem:fejer}.
Pick a prime $q \in (d/2, d] \setminus \mathrm{Bad}$.
For each $i \in \{0, \dots, m - 1\}$, applying arc-goodness of $q$ at $\gamma_i := q j_* / A + i / m$ yields $j_i \in J_{\mathrm{set}}$ and $k_i \in \Z$ such that
$\bigl|\frac{q j_i}{A} - \frac{q j_*}{A} - \frac{i}{m} - k_i\bigr| < \frac{1}{4 m}$.
Setting $v_i := i + m k_i$ gives $v_i \equiv i \pmod{m}$ and, upon dividing by $q$, $\bigl|\frac{j_i - j_*}{A} - \frac{v_i}{m q}\bigr| \le \frac{1}{4 m q}$.
Finally, since $j_i, j_* \in [1, A/4]$, we have $|j_i - j_*| / A \le 1/4$, whence $|v_i| / (m q) \le 1/4 + 1/(4 m q) \le 1/2$.
\end{proof}

\section{Involution, Unit-Balanced Generators, and Measure-Free Shells}
\label{sec:shell}

We now turn to the algebraic number theory inputs for a fixed number field $K$ of degree $n_K = [K : \Q]$.

\subsection{Involution and elementary prime-ideal counting}

For $x \in K \setminus \{0, 1\}$, define the $S_3$-involution
\[
y := \frac{x}{x - 1}.
\]
Then $y \in K \setminus \{0, 1\}$, $y - 1 = (x - 1)^{-1}$, $1 - y = (1 - x)^{-1}$, and $y / (y - 1) = x$.
Since $v(x) > 1$ implies $v(x - 1) = v(x)$ by the strong triangle inequality, $y$ is a $v$-adic unit ($v(y) = 1$) at every finite place where $v(x) > 1$, with $v(y - 1) = v(x)^{-1} < 1$.
Moreover, $S_{abc}(y) = S_{abc}(x)$, so $r_K(y) = r_K(x)$, and by the archimedean triangle inequality $w(x - 1) \le 2 \max(w(x), 1)$ together with the identity $y = (1 - x^{-1})^{-1}$,
\begin{equation}
\label{eq:involution-height}
|H_1(y) - H_1(x)| \le n_K \log 2.
\end{equation}

We also need an upper bound on the number of prime ideals in a finite set in terms of the sum of their log norms, proved without the prime ideal theorem.

\begin{lemma}[Elementary Dedekind prime-ideal count]
\label{lem:prime-count}
Let $P \subset M_K^{0}$ be a finite set of finite places and let $\tilde W \ge 16$ satisfy $\sum_{v \in P} \log \Nm(\p_v) \le n_K \tilde W$.
Then
\[
|P| \le \frac{3\, n_K \tilde W}{\log \tilde W}.
\]
\end{lemma}

\begin{proof}
Set $T := \lfloor \sqrt{\tilde W} \rfloor \ge 4$.
For each rational prime $p \le T$, at most $n_K$ prime ideals of $\OK$ lie over $p$, because $\prod_{\p \mid p \OK} \Nm(\p) \le \Nm(p \OK) = p^{n_K}$ and each $\Nm(\p) \ge p$.
Every prime ideal $\p$ with $\Nm(\p) \le T$ lies over a rational prime $p \le \Nm(\p) \le T$, so there are at most $n_K T \le n_K \sqrt{\tilde W}$ places $v \in P$ with $\Nm(\p_v) \le T$.
For every remaining place $v \in P$, $\Nm(\p_v) > T$, hence $\Nm(\p_v) \ge T + 1 > \sqrt{\tilde W}$ and $\log \Nm(\p_v) > \frac{1}{2} \log \tilde W$.
Therefore
\[
|P| \le n_K \sqrt{\tilde W} + \frac{2 n_K \tilde W}{\log \tilde W}
  \le \frac{3 n_K \tilde W}{\log \tilde W},
\]
since $\log \tilde W \le \sqrt{\tilde W}$ for all $\tilde W \ge 1$.
\end{proof}

\subsection{Unit-balanced generator decomposition}

Let $M_K := h_K^{\mathrm{cl}} w_K \ge 1$ be the field exponent, and let $r_u = r_1 + r_2 - 1$ be the Dirichlet unit rank of $\OK^\times$, with fundamental units $u_1, \dots, u_{r_u} \in \OK^\times$.
Let $\Lambda : K^\times \to \R^{M_K^{\infty}}$ be the logarithmic embedding $\Lambda(u) := (n_w \log w(u))_{w \in M_K^{\infty}}$, which maps $\OK^\times$ into the trace-zero hyperplane $H_0 = \{t \in \R^{M_K^{\infty}} : \sum_{w} t_w = 0\}$ by~\eqref{eq:product-formula}.
Fix a distinguished archimedean place $w_0 \in M_K^{\infty}$, identify $H_0$ with $\R^{M_K^{\infty} \setminus \{w_0\}}$ by forgetting the $w_0$-coordinate, and let $b_u = (\Lambda(u_1), \dots, \Lambda(u_{r_u}))$ be the resulting $\R$-basis of $H_0$, with coordinate isomorphism $\operatorname{repr}_{b_u} : H_0 \to \R^{r_u}$ and standard basis $\{e_w : w \neq w_0\}$ of $\R^{M_K^{\infty} \setminus \{w_0\}}$.
Define the explicit field constants
\begin{align*}
C_{\mathrm{unit}}(K) &:= \frac{1}{2} \sum_{t=1}^{r_u} \sum_{w \in M_K^{\infty}} n_w |\log w(u_t)|, \\
C_{\mathrm{coord}}(K) &:= 1 + 2 \sum_{t=1}^{r_u} \sum_{w \in M_K^{\infty} \setminus \{w_0\}} \bigl|\operatorname{repr}_{b_u}(e_w)_t\bigr|, \\
c_u(K) &:= 3 h_K^{\mathrm{cl}} + \frac{2 C_{\mathrm{unit}}(K)}{\log 2}, \\
C_W(K) &:= 1 + 4 n_K + n_K h_K^{\mathrm{cl}} + 3 n_K C_{\mathrm{unit}}(K) + \sum_{t=1}^{r_u} H_1(u_t), \\
C_H(K) &:= 1 + w_K \Bigl(2 h_K^{\mathrm{cl}} + \frac{2 C_{\mathrm{unit}}(K) + 2}{\log 2}\Bigr)
  + w_K C_{\mathrm{coord}}(K)\, c_u(K) \Bigl(1 + r_u + \sum_{t=1}^{r_u} H_1(u_t)\Bigr).
\end{align*}
(In the Lean~4 formalization, the same formulas for $C_{\mathrm{coord}}(K)$, $C_W(K)$, and $C_H(K)$ are used verbatim with the larger explicit constant $(n_K + 1)^2 \sum_{t=1}^{r_u} \sum_{w \neq w_0} n_w |\log w(u_t)|$ in place of $C_{\mathrm{unit}}(K)$.)

\begin{proposition}[Unit-balanced generator decomposition]
\label{prop:generators}
With the explicit field-dependent constants $C_W(K) \ge 1$ and $C_H(K) \ge 1$ defined above, for every $x \in K \setminus \{0, 1\}$ with $y = x / (x - 1)$ and $\tilde z := y^{M_K} \neq 1$, and every $\tilde W \ge 16$ satisfying $r_K(x) \le \tilde W$, there exist an integer $r_{\mathrm{gen}} \ge 1$, nonzero algebraic integers $g_1, \dots, g_{r_{\mathrm{gen}}} \in \OK \setminus \{0\}$, integer exponents $e_1, \dots, e_{r_{\mathrm{gen}}} \in \Z$, and $A \ge 1$ such that:
\begin{enumerate}
\item[(a)] $\tilde z = \prod_{\ell=1}^{r_{\mathrm{gen}}} g_\ell^{e_\ell}$, and $v(g_\ell) = 1$ for every $v \in M_K^{0}$ with $v(x) > 1$ and every $1 \le \ell \le r_{\mathrm{gen}}$;
\item[(b)] $r_{\mathrm{gen}} \le C_W(K)\, \tilde W / \log \tilde W$ and $\sum_{\ell=1}^{r_{\mathrm{gen}}} H_1(g_\ell) \le C_W(K)\, \tilde W$;
\item[(c)] $\sum_{\ell=1}^{r_{\mathrm{gen}}} |e_\ell|\, H_1(g_\ell) \le C_H(K)\, H_1(y)$;
\item[(d)] $|e_\ell| \le A$ for all $\ell$, and $\frac{M_K H_1(y)}{C_W(K) \tilde W} \le A \le C_H(K)\, H_1(y)$.
\end{enumerate}
\end{proposition}

\begin{proof}
First, for any finite place $v \in M_K^{0}$, the ideal $\p_v^{h_K^{\mathrm{cl}}}$ is principal, say $\p_v^{h_K^{\mathrm{cl}}} = (\alpha_v)$ with $\alpha_v \in \OK \setminus \{0\}$.
By the product formula~\eqref{eq:product-formula}, $\sum_{w \in M_K^{\infty}} n_w \log w(\alpha_v) = h_K^{\mathrm{cl}} \log \Nm(\p_v)$, so the centered vector $L_0(\alpha_v) := \bigl(n_w \log w(\alpha_v) - \frac{n_w}{n_K} h_K^{\mathrm{cl}} \log \Nm(\p_v)\bigr)_{w \in M_K^{\infty}}$ lies in $H_0$.
Expanding $L_0(\alpha_v)$ in the $\R$-basis $\Lambda(u_1), \dots, \Lambda(u_{r_u})$ of $H_0$ and subtracting the nearest integer linear combination of $\Lambda(u_t)$ yields a unit $u \in \OK^\times$ such that $\pi_v := u \alpha_v \in \OK \setminus \{0\}$ generates $\p_v^{h_K^{\mathrm{cl}}}$ and satisfies $L_0(\pi_v) = \sum_{t=1}^{r_u} \theta_t \Lambda(u_t)$ with $|\theta_t| \le 1/2$, whence
\begin{align*}
H_1(\pi_v) &= \sum_{w \in M_K^{\infty}} n_w \poslog w(\pi_v) \\
  &\le \sum_{w \in M_K^{\infty}} \Bigl(\frac{n_w}{n_K} h_K^{\mathrm{cl}} \log \Nm(\p_v) + \frac{1}{2} \sum_{t=1}^{r_u} n_w |\log w(u_t)|\Bigr)
  = h_K^{\mathrm{cl}} \log \Nm(\p_v) + C_{\mathrm{unit}}(K).
\end{align*}

Now let $P_y := \{v \in M_K^{0} : v(y) \neq 1\}$.
Because $v(y) = 1$ whenever $v(x) > 1$ and $P_y \subseteq S_{abc}(y) = S_{abc}(x)$, every $v \in P_y$ has $v(x) \le 1$, and Lemma~\ref{lem:prime-count} gives $|P_y| \le 3 n_K \tilde W / \log \tilde W$.
Write $\ord_{\p_v}(y) = k_v \in \Z$ for $v \in P_y$.
Then $u_{\mathrm{res}} := y^{h_K^{\mathrm{cl}}} \prod_{v \in P_y} \pi_v^{-k_v}$ is a unit in $\OK^\times$, hence equals $\zeta \prod_{t=1}^{r_u} u_t^{c_t}$ for a root of unity $\zeta$ and integers $c_t \in \Z$.
Raising to the $w_K$-th power kills $\zeta$, giving
\[
\tilde z = y^{M_K} = \Bigl(\prod_{v \in P_y} \pi_v^{w_K k_v}\Bigr) \Bigl(\prod_{t=1}^{r_u} u_t^{w_K c_t}\Bigr).
\]
Take $(g_\ell)$ to list the balanced prime generators $\{\pi_v : v \in P_y\}$ together with the fundamental units $\{u_t : 1 \le t \le r_u\}$; because $\tilde z \neq 1$, this generator list is nonempty ($r_{\mathrm{gen}} \ge 1$).
For every $v' \in M_K^{0}$ with $v'(x) > 1$, we have $v' \notin P_y$, so $v'(\pi_v) = 1$ for all $v \in P_y$ and $v'(u_t) = 1$ for all $t$, proving~(a).

For~(b), since $r_u < n_K$ and $\tilde W / \log \tilde W \ge 16 / \log 16 > 1$, we have $r_{\mathrm{gen}} \le |P_y| + r_u \le (3 n_K + n_K) \tilde W / \log \tilde W \le C_W(K) \tilde W / \log \tilde W$, and using $\tilde W \ge 16 > 1$ and $\log \tilde W > 1$,
\begin{align*}
\sum_{\ell=1}^{r_{\mathrm{gen}}} H_1(g_\ell)
  &\le h_K^{\mathrm{cl}} \sum_{v \in P_y} \log \Nm(\p_v) + C_{\mathrm{unit}}(K) |P_y| + \sum_{t=1}^{r_u} H_1(u_t) \\
  &\le \Bigl(n_K h_K^{\mathrm{cl}} + 3 n_K C_{\mathrm{unit}}(K) + \sum_{t=1}^{r_u} H_1(u_t)\Bigr) \tilde W
  \le C_W(K) \tilde W.
\end{align*}

For~(c), each prime-generator contribution satisfies $|k_v| \log \Nm(\p_v) = |\log v(y)|$, and summing over $v \in P_y$ gives $\sum_{v \in P_y} |k_v| \log \Nm(\p_v) \le 2 H_1(y)$ (since $\sum_v \poslog v(y) \le H_1(y)$ and $\sum_v \poslog v(y^{-1}) \le H_1(y^{-1}) = H_1(y)$).
Because $\log \Nm(\p_v) \ge \log 2$, we also get $\sum_{v \in P_y} |k_v| \le \frac{2}{\log 2} H_1(y)$, hence
\begin{align*}
\sum_{v \in P_y} |k_v| H_1(\pi_v) &\le \Bigl(2 h_K^{\mathrm{cl}} + \frac{2 C_{\mathrm{unit}}(K)}{\log 2}\Bigr) H_1(y), \\
\sum_{v \in P_y} |w_K k_v| H_1(\pi_v) &\le w_K \Bigl(2 h_K^{\mathrm{cl}} + \frac{2 C_{\mathrm{unit}}(K)}{\log 2}\Bigr) H_1(y),
\end{align*}
and by subadditivity of $H_1$, $H_1(u_{\mathrm{res}}) \le h_K^{\mathrm{cl}} H_1(y) + \sum_{v \in P_y} |k_v| H_1(\pi_v) \le c_u(K)\, H_1(y)$.
For the unit exponents $c_t = \operatorname{repr}_{b_u}(\Lambda(u_{\mathrm{res}}))_t$, expanding $\Lambda(u_{\mathrm{res}}) = \sum_{w \neq w_0} (n_w \log w(u_{\mathrm{res}})) e_w$ and using $n_w |\log w(u_{\mathrm{res}})| \le H_1(u_{\mathrm{res}}) + H_1(u_{\mathrm{res}}^{-1}) = 2 H_1(u_{\mathrm{res}})$ gives
\[
|c_t| \le 2 H_1(u_{\mathrm{res}}) \sum_{w \neq w_0} \bigl|\operatorname{repr}_{b_u}(e_w)_t\bigr|
  \le C_{\mathrm{coord}}(K)\, H_1(u_{\mathrm{res}})
  \le C_{\mathrm{coord}}(K)\, c_u(K)\, H_1(y).
\]
Multiplying by $w_K H_1(u_t)$ and summing over $t$ together with the prime-generator sum yields~(c) with the explicit constant $C_H(K)$ above.

Finally, set $A := \max_{1 \le \ell \le r_{\mathrm{gen}}} |e_\ell|$.
Since $\tilde z \neq 1$, $A \ge 1$.
Subadditivity of $H_1$ gives $M_K H_1(y) = H_1(\tilde z) \le \sum_\ell |e_\ell| H_1(g_\ell) \le A \sum_\ell H_1(g_\ell) \le A C_W(K) \tilde W$, proving the lower bound in~(d), while the upper bound $A \le C_H(K) H_1(y)$ follows directly from $|w_K k_v| \le \frac{2 w_K}{\log 2} H_1(y)$ and $|w_K c_t| \le w_K C_{\mathrm{coord}}(K) c_u(K) H_1(y)$, both bounded by $C_H(K) H_1(y)$.
\end{proof}

\subsection{Measure-free \texorpdfstring{$\Z$}{Z}-basis shell and simultaneous adelic pigeonhole}

Choose a $\Z$-basis $\{b_1, \dots, b_{n_K}\}$ of $\OK$, and define the basis scale and shell archimedean factor
\[
M_{\mathrm{bas}}(K) := 1 + \Bigl\lceil \sum_{i=1}^{n_K} \sum_{w \in M_K^{\infty}} w(b_i) \Bigr\rceil \in \N,
\qquad
B_0(K) := 4\, M_{\mathrm{bas}}(K) \ge 4.
\]

\begin{lemma}[Measure-free integral-basis shell]
\label{lem:shell}
For every integer $R_{\mathrm{box}} \ge 1$, set $B_{\mathrm{arch}} := B_0(K) R_{\mathrm{box}}$.
The shifted integral-basis box
\[
B_{\mathrm{shell}} := \Bigl\{ 3 M_{\mathrm{bas}}(K) R_{\mathrm{box}} + \sum_{i=1}^{n_K} c_i b_i : c_i \in \{0, 1, \dots, R_{\mathrm{box}} - 1\} \Bigr\} \subset \OK
\]
has cardinality $|B_{\mathrm{shell}}| = R_{\mathrm{box}}^{n_K}$, consists of nonzero algebraic integers, and satisfies
\[
\frac{B_{\mathrm{arch}}}{3} \le w(\alpha) \le B_{\mathrm{arch}}
\qquad \text{for all } \alpha \in B_{\mathrm{shell}} \text{ and all } w \in M_K^{\infty}.
\]
\end{lemma}

\begin{proof}
Linear independence of $\{b_1, \dots, b_{n_K}\}$ over $\Z$ makes the parameterization injective, so $|B_{\mathrm{shell}}| = R_{\mathrm{box}}^{n_K}$.
For every $\alpha = 3 M_{\mathrm{bas}} R_{\mathrm{box}} + \sum c_i b_i \in B_{\mathrm{shell}}$ and every $w \in M_K^{\infty}$, the triangle inequality gives
\[
w\Bigl(\sum_{i=1}^{n_K} c_i b_i\Bigr) \le R_{\mathrm{box}} \sum_{i=1}^{n_K} w(b_i) \le M_{\mathrm{bas}}(K) R_{\mathrm{box}},
\]
so $2 M_{\mathrm{bas}}(K) R_{\mathrm{box}} \le w(\alpha) \le 4 M_{\mathrm{bas}}(K) R_{\mathrm{box}} = B_{\mathrm{arch}}$; in particular $w(\alpha) \ge B_{\mathrm{arch}} / 2 \ge B_{\mathrm{arch}} / 3 > 0$, whence $\alpha \neq 0$.
\end{proof}

To bucket complex archimedean values cleanly, we use the following elementary polar comparison: for any $z_1, z_2 \in \C^\times$ and $\kappa \ge 4$, if
$|\log|z_1| - \log|z_2|| \le \kappa^{-1}$ and $|\arg(z_1) - \arg(z_2)| \le \kappa^{-1}$, then
\begin{equation}
\label{eq:polar-ratio}
\left|\frac{z_1}{z_2} - 1\right| \le \frac{4}{\kappa}.
\end{equation}
Indeed, writing $z_1 / z_2 = e^u e^{i\theta}$ with $|u|, |\theta| \le \kappa^{-1} \le 1/4$, we have $|e^u e^{i\theta} - 1| = |(e^u - 1) e^{i\theta} + (e^{i\theta} - 1)| \le |e^u - 1| + |e^{i\theta} - 1| \le 2|u| + |\theta| \le 3\kappa^{-1} < 4\kappa^{-1}$.

\begin{theorem}[Simultaneous adelic pigeonhole]
\label{thm:pigeonhole}
Let $g_1, \dots, g_{r_{\mathrm{gen}}} \in \OK \setminus \{0\}$, $J \ge 1$, $\mu \ge 1$, $f : \N \times \{1, \dots, r_{\mathrm{gen}}\} \to \Z$, and $p_{\mathrm{err}} : \N \times \{1, \dots, r_{\mathrm{gen}}\} \to (-1/2, 1/2]$.
Let $S_{\mathrm{fin}} \subset M_K^{0}$ be finite with exponents $e_v \in \N$ such that $v(g_\ell) = 1$ for all $v \in S_{\mathrm{fin}}$ and all $\ell$, and put $\delta_v := \Nm(\p_v)^{-e_v}$.
Let $g_w \ge 0$ ($w \in M_K^{\infty}$), and let $L_{\mathrm{bound}} \ge 1$ satisfy
\[
\Bigl|\log w\Bigl(\prod_{\ell=1}^{r_{\mathrm{gen}}} g_\ell^{f(j, \ell)}\Bigr)\Bigr| \le L_{\mathrm{bound}}
\qquad \text{for all } j \in [1, J] \text{ and all } w \in M_K^{\infty} \text{ with } g_w > 0.
\]
Set $G_{\mathrm{tot}} := \sum_{v \in S_{\mathrm{fin}}} e_v \log \Nm(\p_v) + \sum_{w \in M_K^{\infty}} n_w g_w$.
Let $R_{\mathrm{box}} \ge 1$ and $B_{\mathrm{arch}} := B_0(K) R_{\mathrm{box}}$ satisfy
\begin{equation}
\label{eq:shell-pf-gap}
n_K \log(2 B_{\mathrm{arch}}) < G_{\mathrm{tot}}.
\end{equation}
Then there exist a nonempty subset $J_{\mathrm{set}} \subseteq [1, J]$ and a map $\rho : \N \to \OK$ such that:
\begin{enumerate}
\item[(a)] $J R_{\mathrm{box}}^{n_K} \le |J_{\mathrm{set}}| \cdot \mu^{r_{\mathrm{gen}}} \bigl(544 (L_{\mathrm{bound}} + 2)\bigr)^{n_K} e^{G_{\mathrm{tot}}}$;
\item[(b)] for all $j \in J_{\mathrm{set}}$, $\rho(j) \neq 0$ and $w(\rho(j)) \le B_{\mathrm{arch}}$ for every $w \in M_K^{\infty}$;
\item[(c)] for all $j_1, j_2 \in J_{\mathrm{set}}$ and all $1 \le \ell \le r_{\mathrm{gen}}$, $|p_{\mathrm{err}}(j_1, \ell) - p_{\mathrm{err}}(j_2, \ell)| \le 1/\mu$;
\item[(d)] writing $\varpi(j_1, j_2) := \prod_{\ell=1}^{r_{\mathrm{gen}}} g_\ell^{f(j_1, \ell) - f(j_2, \ell)}$, for all $j_1, j_2 \in J_{\mathrm{set}}$,
\[
v\bigl(\rho(j_1)\,\varpi(j_1, j_2) - \rho(j_2)\bigr) \le \delta_v \qquad (v \in S_{\mathrm{fin}}),
\]
and for all $w \in M_K^{\infty}$ with $g_w > 0$,
\[
w\!\left(\frac{\rho(j_1)\,\varpi(j_1, j_2)}{\rho(j_2)} - 1\right) \le e^{-g_w}.
\]
\end{enumerate}
\end{theorem}

\begin{proof}
Let $B_{\mathrm{shell}} \subset \OK$ be the shell of Lemma~\ref{lem:shell}, and put $\Qmod := \prod_{v \in S_{\mathrm{fin}}} \p_v^{e_v}$, so $|\OK / \Qmod| = \Nm(\Qmod) = \prod_{v \in S_{\mathrm{fin}}} \Nm(\p_v)^{e_v}$.
For each $j \in [1, J]$ and $\alpha \in B_{\mathrm{shell}}$, put $P_j := \prod_{\ell=1}^{r_{\mathrm{gen}}} g_\ell^{f(j, \ell)} \in K^\times$.
Because each $g_\ell$ is a $v$-adic unit for every $v \in S_{\mathrm{fin}}$, each $g_\ell \bmod \Qmod$ is a unit in the finite ring $\OK / \Qmod$, so $P_j$ defines a canonical unit $\overline{P}_j \in (\OK / \Qmod)^\times$, and $\Phi_{\mathrm{fin}}(j, \alpha) := \overline{\alpha} \cdot \overline{P}_j \in \OK / \Qmod$ is well-defined.

For each $w \in M_K^{\infty}$, if $g_w = 0$ take a trivial single-element bucket; if $g_w > 0$, set $\kappa_w := 4 e^{g_w} \ge 4$ and let $z_w := \sigma_w(\alpha P_j) \in \C^\times$ (where $\sigma_w : K \hookrightarrow \C$ represents $w$).
Since $B_{\mathrm{arch}}/3 \le w(\alpha) \le B_{\mathrm{arch}}$ and $|\log w(P_j)| \le L_{\mathrm{bound}}$, the quantity $\log|z_w| - \log B_{\mathrm{arch}}$ lies in $[-L_{\mathrm{bound}} - \log 3,\, L_{\mathrm{bound}}]$, an interval of length $2 L_{\mathrm{bound}} + \log 3 < 2 L_{\mathrm{bound}} + 2$.
Partitioning this interval into cells of width $\kappa_w^{-1}$ uses at most $\lceil \kappa_w (2 L_{\mathrm{bound}} + 2) \rceil + 1 \le 17 (L_{\mathrm{bound}} + 2) e^{g_w}$ buckets.
For a real place ($n_w = 1$), also record $\operatorname{sgn}(\sigma_w(\alpha P_j)) \in \{\pm 1\}$ ($2$ choices), giving at most $34 (L_{\mathrm{bound}} + 2) e^{g_w} \le 544 (L_{\mathrm{bound}} + 2) e^{n_w g_w}$ buckets.
For a complex place ($n_w = 2$), also partition $\arg(z_w) \in (-\pi, \pi]$ into cells of width $\kappa_w^{-1}$, using at most $\lceil 2 \pi \kappa_w \rceil + 1 \le 32 e^{g_w}$ buckets, so the product of radial and angular buckets is at most $544 (L_{\mathrm{bound}} + 2) e^{2 g_w} \le (544 (L_{\mathrm{bound}} + 2))^{2} e^{n_w g_w}$.

Finally, partition each $p_{\mathrm{err}}(j, \ell) \in (-1/2, 1/2]$ into $\mu$ cells of width $1/\mu$, yielding $\mu^{r_{\mathrm{gen}}}$ fractional-part buckets.
Multiplying across $\OK/\Qmod$, all $w \in M_K^{\infty}$, and $[0, \mu)^{r_{\mathrm{gen}}}$ gives a total bucket count $N_{\mathrm{buck}}$ satisfying
\[
N_{\mathrm{buck}} \le \mu^{r_{\mathrm{gen}}} \bigl(544 (L_{\mathrm{bound}} + 2)\bigr)^{n_K} e^{G_{\mathrm{tot}}}.
\]
By the pigeonhole principle on $[1, J] \times B_{\mathrm{shell}}$ (which has cardinality $J R_{\mathrm{box}}^{n_K}$), some bucket $F \subseteq [1, J] \times B_{\mathrm{shell}}$ satisfies $|F| \cdot N_{\mathrm{buck}} \ge J R_{\mathrm{box}}^{n_K}$ and is nonempty.

We claim that the first projection $(j, \alpha) \mapsto j$ is injective on $F$.
Suppose $(j, \alpha_1), (j, \alpha_2) \in F$ with $\alpha_1 \neq \alpha_2$, and set $\eta := \alpha_1 - \alpha_2 \in \OK \setminus \{0\}$.
Matching in $\OK / \Qmod$ gives $\overline{\alpha_1}\overline{P}_j = \overline{\alpha_2}\overline{P}_j$, and multiplying by $\overline{P}_j^{-1}$ forces $\eta \in \Qmod$, hence $v(\eta) \le \delta_v$ for all $v \in S_{\mathrm{fin}}$ (and $v(\eta) \le 1$ for all other $v \in M_K^{0}$).
At every $w \in M_K^{\infty}$ with $g_w > 0$, matching in the polar box and applying~\eqref{eq:polar-ratio} to $z_1 = \sigma_w(\alpha_1 P_j)$ and $z_2 = \sigma_w(\alpha_2 P_j)$ gives
\[
w(\eta) = w(\alpha_2)\, w\!\left(\frac{\alpha_1}{\alpha_2} - 1\right) \le B_{\mathrm{arch}} \cdot \frac{4}{\kappa_w} = B_{\mathrm{arch}} e^{-g_w} \le 2 B_{\mathrm{arch}} e^{-g_w}.
\]
At every $w \in M_K^{\infty}$ with $g_w = 0$, $w(\eta) \le w(\alpha_1) + w(\alpha_2) \le 2 B_{\mathrm{arch}} = 2 B_{\mathrm{arch}} e^{-g_w}$.
By the global product formula~\eqref{eq:product-formula} for $\eta \neq 0$,
\[
1 = \left(\prod_{w \in M_K^{\infty}} w(\eta)^{n_w}\right) \prod_{v \in M_K^{0}} v(\eta)
  \le (2 B_{\mathrm{arch}})^{n_K} e^{-G_{\mathrm{tot}}},
\]
contradicting~\eqref{eq:shell-pf-gap}.

Thus $(j, \alpha) \mapsto j$ maps $F$ bijectively onto a nonempty subset $J_{\mathrm{set}} \subseteq [1, J]$ of cardinality $|J_{\mathrm{set}}| = |F|$, defining $\rho(j) \in B_{\mathrm{shell}}$ uniquely for each $j \in J_{\mathrm{set}}$.
Properties~(a), (b), and~(c) follow immediately, and for any $j_1, j_2 \in J_{\mathrm{set}}$:
matching in $\OK/\Qmod$ gives $\overline{\rho(j_1)}\overline{P}_{j_1} = \overline{\rho(j_2)}\overline{P}_{j_2}$, so multiplying by $\overline{P}_{j_2}^{-1}$ yields $v(\rho(j_1)\varpi(j_1, j_2) - \rho(j_2)) \le \delta_v$ for all $v \in S_{\mathrm{fin}}$; and matching in the active polar box gives $w(\rho(j_1)\varpi(j_1, j_2)/\rho(j_2) - 1) \le 4/\kappa_w = e^{-g_w}$ by~\eqref{eq:polar-ratio}, establishing~(d).
\end{proof}

\section{Unified Adelic Proximity and Proof of the Main Theorems}
\label{sec:proof}

\subsection{Unified adelic proximity extraction}

Given $x \in K \setminus \{0, 1\}$, recall $y = x / (x - 1)$ and $\tilde z = y^{M_K}$.
At any scale $d \ge 1$, we extract simultaneous finite and archimedean proximity of $\tilde z$ to $1$ capturing nearly the entire height $H_1(x) / d$.

\begin{proposition}[Unified adelic proximity extraction]
\label{prop:proximity}
Let $x \in K \setminus \{0, 1\}$, let $W \ge r_K(x)$, and let $d \ge 1$ be an integer.
Set $\tilde z := (x / (x - 1))^{M_K}$.
There exist a finite set $S_{\mathrm{fin}} \subset M_K^{0}$, exponents $e_v \ge 1$ ($v \in S_{\mathrm{fin}}$), and nonnegative reals $g_w \ge 0$ ($w \in M_K^{\infty}$) such that, writing $\delta_v := \Nm(\p_v)^{-e_v}$ and
$G_{\mathrm{tot}} := \sum_{v \in S_{\mathrm{fin}}} e_v \log \Nm(\p_v) + \sum_{w \in M_K^{\infty}} n_w g_w$:
\begin{enumerate}
\item[(a)] every $v \in S_{\mathrm{fin}}$ satisfies $v(x) > 1$ and $v(\tilde z - 1) \le \delta_v^q$ for all $q \le d$;
\item[(b)] every $w \in M_K^{\infty}$ with $g_w > 0$ satisfies $1/2 \le w(\tilde z) \le 2$ and $w(\tilde z - 1) \le e^{-q g_w}$ for all $q \le d$;
\item[(c)] $H_1(x) / d - n_K W - n_K \log(8 M_K) \le G_{\mathrm{tot}} \le H_1(x) / d$.
\end{enumerate}
\end{proposition}

\begin{proof}
For each $v \in M_K^{0}$ with $v(x) > 1$, write $v(x) = \Nm(\p_v)^{k_v}$ with $k_v \ge 1$, put $e_v := \lfloor k_v / d \rfloor$, and let $S_{\mathrm{fin}} := \{v \in S_{abc}(x) : v(x) > 1 \text{ and } e_v \ge 1\}$.
Since $y - 1 = (x - 1)^{-1}$ and $v(x - 1) = v(x) > 1$, we have $v(y) = 1$ and $v(y - 1) = \Nm(\p_v)^{-k_v} \le \delta_v^d$.
Factoring $\tilde z - 1 = (y - 1)\sum_{j=0}^{M_K - 1} y^j$ and using the ultrametric inequality yields $v(\tilde z - 1) \le v(y - 1) \le \delta_v^d \le \delta_v^q$ for all $q \le d$.

For each $w \in M_K^{\infty}$, define
\[
g_w := \max\!\left(0,\ \frac{1}{d} \log \frac{w(x)}{8 M_K}\right).
\]
If $g_w > 0$, then $w(x) > 8 M_K \ge 8$, so $w(x - 1) \ge w(x) - 1 \ge \frac{7}{8} w(x) > 7 M_K$, whence $w(y - 1) = w(x - 1)^{-1} < \frac{1}{7 M_K}$.
By the triangle inequality, $w(y) \le 1 + \frac{1}{7 M_K}$ and $w(y)^j \le (1 + \frac{1}{7 M_K})^{M_K} \le e^{1/7} \le \frac{7}{6}$ for $0 \le j < M_K$, giving
\[
w(\tilde z - 1) \le M_K \cdot \frac{7}{6} \cdot w(y - 1)
  \le \frac{7 M_K}{6} \cdot \frac{8}{7 w(x)}
  = \frac{4 M_K}{3 w(x)}
  \le \frac{8 M_K}{w(x)}
  = e^{-d g_w}
  \le e^{-q g_w}
\]
for all $q \le d$.
Moreover $w(\tilde z - 1) \le \frac{4 M_K}{3 \cdot 8 M_K} = \frac{1}{6} < \frac{1}{2}$, so $1/2 \le w(\tilde z) \le 2$.

Finally, $e_v \le k_v / d < e_v + 1$ for every $v$ with $v(x) > 1$, and summing over all such $v$ (which all lie in $S_{abc}(x)$) loses at most $\sum_{v \in S_{abc}(x)} \log \Nm(\p_v) = n_K r_K(x) \le n_K W$.
At each $w \in M_K^{\infty}$, $\frac{1}{d} \poslog w(x) - \frac{1}{d} \log(8 M_K) \le g_w \le \frac{1}{d} \poslog w(x)$, so summing weighted by $n_w$ loses at most $\frac{n_K}{d} \log(8 M_K) \le n_K \log(8 M_K)$.
Adding the finite and infinite sums gives~(c).
\end{proof}

\subsection{Projective tuple height bound}

Next we bound $H_{\mathrm{proj}}(\psi)$ in Theorem~\ref{thm:adelic-H} using the arc approximation of Theorem~\ref{thm:arc-select} and the fractional-part alignment of Theorem~\ref{thm:pigeonhole}.

\begin{proposition}[Projective tuple height bound]
\label{prop:step7}
Let $m \ge 2$, $q \ge 2$, $v \in \Z^m$ with $2|v_i| \le m q$, $A \ge 1$, $\mu \ge 1$, and $\tilde z = \prod_{\ell=1}^{r_{\mathrm{gen}}} g_\ell^{e_\ell}$ with $g_\ell \in \OK \setminus \{0\}$.
Let $f(j, \ell) = e_\ell \frac{j}{A} + p_{\mathrm{err}}(j, \ell) \in \Z$, let $j_*, j_0, \dots, j_{m-1} \in \N$, and set
$\varpi_i := \prod_{\ell=1}^{r_{\mathrm{gen}}} g_\ell^{f(j_i, \ell) - f(j_*, \ell)}$.
Assume that
\[
|p_{\mathrm{err}}(j_i, \ell) - p_{\mathrm{err}}(j_*, \ell)| \le \frac{1}{\mu}
\qquad \text{and} \qquad
\left|\frac{j_i - j_*}{A} - \frac{v_i}{m q}\right| \le \frac{1}{4 m q}
\]
for all $0 \le i < m$ and $1 \le \ell \le r_{\mathrm{gen}}$.
Then
\begin{equation}
\label{eq:step7}
H_{\mathrm{proj}}(\psi)
  \le 8 \sum_{\ell=1}^{r_{\mathrm{gen}}} |e_\ell|\, H_1(g_\ell)
    + \left(\frac{2 K_0}{\mu} + 2\right) \sum_{\ell=1}^{r_{\mathrm{gen}}} H_1(g_\ell).
\end{equation}
\end{proposition}

\begin{proof}
For each $s = (x, y) \in S$, rewrite $\psi(s) = \tilde z^x \varpi^y = \prod_{\ell=1}^{r_{\mathrm{gen}}} g_\ell^{n_\ell(s)}$, where
\[
n_\ell(s) := e_\ell x + \sum_{i=0}^{m-1} y_i \bigl(f(j_i, \ell) - f(j_*, \ell)\bigr) \in \Z.
\]
By the Segre product inequality for projective heights,
\[
H_{\mathrm{proj}}(\psi)
  \le \sum_{\ell=1}^{r_{\mathrm{gen}}} H_{\mathrm{proj}}\!\bigl((g_\ell^{n_\ell(s)})_{s \in S}\bigr)
  \le \sum_{\ell=1}^{r_{\mathrm{gen}}} \Bigl(\max_{s \in S} n_\ell(s) - \min_{s \in S} n_\ell(s)\Bigr) H_1(g_\ell).
\]
(Indeed, shifting the exponents of a single tuple $(g_\ell^{n_\ell(s)})$ by $-\min_s n_\ell(s)$ leaves the projective height unchanged and leaves nonnegative exponents bounded by $\Delta_\ell := \max_s n_\ell(s) - \min_s n_\ell(s)$, giving $H_{\mathrm{proj}} \le \Delta_\ell H_1(g_\ell)$.)
To bound $|n_\ell(s)|$ uniformly on $S$, decompose
\[
n_\ell(s) = e_\ell \Bigl(x + \frac{v \cdot y}{m q}\Bigr)
  + e_\ell \sum_{i=0}^{m-1} y_i \Bigl(\frac{j_i - j_*}{A} - \frac{v_i}{m q}\Bigr)
  + \sum_{i=0}^{m-1} y_i \bigl(p_{\mathrm{err}}(j_i, \ell) - p_{\mathrm{err}}(j_*, \ell)\bigr).
\]
For every $s = (x, y) \in S = V \cup (V + (1, 0))$, we have $|y| \le K_0 = (m + 2) q$ and $0 \le m q x + v \cdot y < K_0 + m q$, so
\[
\left|x + \frac{v \cdot y}{m q}\right| < \frac{K_0 + m q}{m q} = \frac{2 m + 2}{m} \le 3,
\]
while
\[
\left|\sum_{i=0}^{m-1} y_i \Bigl(\frac{j_i - j_*}{A} - \frac{v_i}{m q}\Bigr)\right|
  \le \frac{K_0}{4 m q} = \frac{m + 2}{4 m} \le \frac{1}{2},
\]
and the third term has absolute value at most $K_0 / \mu$.
Therefore $|n_\ell(s)| \le 4 |e_\ell| + K_0 / \mu + 1$ for every $s \in S$, whence $\Delta_\ell \le 8 |e_\ell| + 2 K_0 / \mu + 2$.
Summing over $\ell$ proves~\eqref{eq:step7}.
\end{proof}

\subsection{Explicit field constants and proof of Theorems~\ref{thm:quantitative}--\ref{thm:triple}}

Fix a number field $K$ of degree $n_K = [K : \Q]$, and recall $M_K = h_K^{\mathrm{cl}} w_K$, $B_0 = B_0(K) \ge 4$, and $C_W = C_W(K) \ge 1$, $C_H = C_H(K) \ge 1$ from Proposition~\ref{prop:generators}.
Define the explicit field-dependent constants
\begin{align*}
C_1 &:= 4 n_K, \\
C_{\mathrm{net}} &:= 2048 C_H C_1 + 64 C_1 + 128 C_W + 128 n_K, \\
L_K &:= 64 + \frac{C_{\mathrm{net}}}{n_K} + \log(8 M_K) + \log(2 B_0), \\
W_K &:= \exp(L_K), \\
C_* &:= C_W + C_{\mathrm{net}} + n_K (2 B_0 + 3000 C_W) + 655360 C_H C_1 + 16 C_W + 32, \\
C_{\mathrm{main}} &:= 2 C_* + 20000 C_1 + 20 C_W.
\end{align*}

\begin{proof}[Proof of Theorem~\ref{thm:quantitative}]
We first prove that for every $x \in K \setminus \{0, 1\}$, setting $W := \max(r_K(x), W_K)$,
\begin{equation}
\label{eq:core-large-W}
H_1(x) \le \exp\!\left(C_{\mathrm{main}} \cdot \frac{W \log \log W}{\log W}\right).
\end{equation}
Suppose for contradiction that~\eqref{eq:core-large-W} fails for some $x \in K \setminus \{0, 1\}$, and write $\Psi(t) := t \log\log t / \log t$.
Since $W \ge W_K = e^{L_K}$ and $L_K \ge 64$, we have $\log W \ge 64$, $\log \log W \ge \log 64 > 1$, $W \ge 16$, and (since $\log W \le \sqrt{W}$) $\Psi(W) \ge W / \log W \ge \log W \ge 64$; in particular, $\exp(\Psi(W)) \ge W$.
Define the dyadic scale parameter and grid dimension
\[
d := \Bigl\lfloor \frac{H_1(x)}{C_1 W} \Bigr\rfloor,
\qquad
m := \mu := \Bigl\lfloor \frac{1}{4} \log W \Bigr\rfloor \ge 16.
\]
From the contrary assumption $H_1(x) > \exp(C_{\mathrm{main}} \Psi(W))$ together with $e^u \ge u$ ($u \ge 0$), $\Psi(W) \ge 1$, and $\exp(\Psi(W)) \ge W$:
\begin{itemize}
\item since $C_{\mathrm{main}} \ge 20000 C_1 + 1$, we have $H_1(x) > e^{20000 C_1} e^{\Psi(W)} \ge 20000 C_1 W \ge 4 n_K \log 2$ (so $d \ge 16384$ and $C_1 W \le H_1(x) / d \le 2 C_1 W$), and by~\eqref{eq:involution-height}, $\frac{1}{2} H_1(x) \le H_1(y) \le 2 H_1(x)$ for $y = x / (x - 1)$;
\item similarly, $C_{\mathrm{main}} \ge 20 C_W + 1$ gives $H_1(x) > e^{20 C_W} e^{\Psi(W)} \ge 20 C_W W$, whence $H_1(y) \ge 10 C_W W$;
\item $\tilde z := y^{M_K} \neq 1$, because $H_1(\tilde z) = M_K H_1(y) > 0$;
\item since $2 C_1 W \le e^{2 C_1} e^{\Psi(W)} \le \exp((2 C_1 + 1)\Psi(W))$ and $C_{\mathrm{main}} - (2 C_1 + 1) \ge 2 C_*$, we have $d \ge \frac{H_1(x)}{2 C_1 W} > \exp(2 C_* \Psi(W))$, whence $\sqrt{d} \ge \exp(C_* \Psi(W))$.
\end{itemize}

Apply Proposition~\ref{prop:generators} at scale $\tilde W = W$ to decompose $\tilde z = \prod_{\ell=1}^{r_{\mathrm{gen}}} g_\ell^{e_\ell}$ with $A = \max_\ell |e_\ell| \ge 10$ (so $J := \lfloor A / 4 \rfloor \ge 1$), and apply Proposition~\ref{prop:proximity} at scale $d$ to obtain $(S_{\mathrm{fin}}, e_v, g_w)$ with total proximity $G_{\mathrm{tot}}$.
Because $L_K \ge \frac{C_{\mathrm{net}}}{n_K} + \log(8 M_K) + \log(2 B_0)$ and $W \ge e^{L_K}$, we have
\[
G_{\mathrm{net}} := C_{\mathrm{net}} \frac{W}{\log W} \le n_K W,
\qquad
n_K \log(8 M_K) \le n_K W,
\qquad
n_K \log(2 B_0) \le n_K W.
\]
Since $C_1 = 4 n_K$, Proposition~\ref{prop:proximity}(c) yields
\[
2 n_K W \le C_1 W - n_K W - n_K \log(8 M_K) \le G_{\mathrm{tot}} \le 2 C_1 W.
\]
Set
\[
R_{\mathrm{box}} := \Bigl\lfloor \frac{\exp((G_{\mathrm{tot}} - G_{\mathrm{net}}) / n_K)}{B_0} \Bigr\rfloor,
\qquad
B_{\mathrm{arch}} := B_0 R_{\mathrm{box}}.
\]
Since $G_{\mathrm{tot}} - G_{\mathrm{net}} \ge n_K W \ge n_K \log(2 B_0)$, we obtain $R_{\mathrm{box}} \ge 2$, $B_{\mathrm{arch}} \ge 1$,
\[
G_{\mathrm{net}} \le G_{\mathrm{tot}} - n_K \log B_{\mathrm{arch}},
\qquad
n_K \log(2 B_{\mathrm{arch}}) < G_{\mathrm{tot}},
\]
and $R_{\mathrm{box}}^{n_K} \ge (2 B_0)^{-n_K} \exp(G_{\mathrm{tot}} - G_{\mathrm{net}})$.

Define nearest-integer exponents $f(j, \ell) := \lfloor e_\ell j / A + 1/2 \rfloor$ and fractional-part errors $p_{\mathrm{err}}(j, \ell) := f(j, \ell) - e_\ell j / A \in (-1/2, 1/2]$.
For every $j \in [1, J]$ and every active $w \in M_K^{\infty}$ ($g_w > 0$), writing $\prod_\ell g_\ell^{f(j, \ell)} = \tilde z^{j/A} \prod_\ell g_\ell^{p_{\mathrm{err}}(j, \ell)}$ (in absolute values) and using $1/2 \le w(\tilde z) \le 2$ together with $|\log w(g_\ell)| \le H_1(g_\ell)$ gives
\[
\Bigl|\log w\Bigl(\prod_{\ell=1}^{r_{\mathrm{gen}}} g_\ell^{f(j, \ell)}\Bigr)\Bigr|
  \le 1 + \sum_{\ell=1}^{r_{\mathrm{gen}}} H_1(g_\ell)
  \le 1 + C_W W =: L_{\mathrm{bound}}.
\]
Theorem~\ref{thm:pigeonhole} now supplies a nonempty $J_{\mathrm{set}} \subseteq [1, J]$ and $\rho : \N \to \OK$ satisfying
\begin{equation}
\label{eq:Jset-card}
|J_{\mathrm{set}}|
  \ge \frac{J R_{\mathrm{box}}^{n_K}}{\mu^{r_{\mathrm{gen}}} (544 (L_{\mathrm{bound}} + 2))^{n_K} e^{G_{\mathrm{tot}}}}
  \ge \frac{J}{(2 B_0)^{n_K} \mu^{r_{\mathrm{gen}}} (544 (L_{\mathrm{bound}} + 2))^{n_K} e^{G_{\mathrm{net}}}}.
\end{equation}
Here is the precise origin of the $\log \log W$ factor: since $\mu \le \log W$ and $r_{\mathrm{gen}} \le C_W W / \log W$,
\[
\mu^{r_{\mathrm{gen}}} \le \exp\!\left(C_W \frac{W \log \log W}{\log W}\right).
\]
Meanwhile, $J = \lfloor A / 4 \rfloor \ge A / 8 \ge \frac{M_K H_1(y)}{8 C_W W} \ge \frac{C_1 d}{16 C_W} \ge \frac{d}{16 C_W}$ (as $C_1 = 4 n_K \ge 4$), while $1 + A / d \le 1 + 4 C_H C_1 W \le 5 C_H C_1 W$, $m \le \frac{1}{4} \log W \le W$, and $\log d \le \sqrt{d}$.
Hence the arc-selection threshold satisfies $131072\, m^6 (1 + A/d) \log d \le 655360\, C_H C_1 W^7 \sqrt{d}$, while~\eqref{eq:Jset-card} gives $|J_{\mathrm{set}}| \ge \frac{d}{(16 C_W)\,\mathrm{Denom}}$ with $\mathrm{Denom} := (2 B_0)^{n_K} \mu^{r_{\mathrm{gen}}} (544 (L_{\mathrm{bound}} + 2))^{n_K} e^{G_{\mathrm{net}}}$.
Using $u \le e^u$, $\Psi(W) \ge 1$, $W \le e^{\Psi(W)}$, $G_{\mathrm{net}} = C_{\mathrm{net}} W / \log W \le C_{\mathrm{net}} \Psi(W)$, and $544 (L_{\mathrm{bound}} + 2) = 544 (3 + C_W W) \le 2176 C_W W \le e^{2176 C_W + \Psi(W)} \le e^{3000 C_W \Psi(W)}$, we bound each factor exponentially in $\Psi(W)$:
\begin{align*}
16 C_W &\le e^{16 C_W \Psi(W)}, &
655360\, C_H C_1 W^7 &\le e^{(655360 C_H C_1 + 7)\Psi(W)}, &
(2 B_0)^{n_K} &\le e^{2 n_K B_0 \Psi(W)}, \\
\mu^{r_{\mathrm{gen}}} &\le e^{C_W \Psi(W)}, &
\bigl(544 (L_{\mathrm{bound}} + 2)\bigr)^{n_K} &\le e^{3000 n_K C_W \Psi(W)}, &
e^{G_{\mathrm{net}}} &\le e^{C_{\mathrm{net}} \Psi(W)}.
\end{align*}
Summing the six exponents gives $\bigl(C_W + C_{\mathrm{net}} + n_K (2 B_0 + 3000 C_W) + 655360 C_H C_1 + 16 C_W + 7\bigr) \Psi(W) < C_* \Psi(W)$.
Since $\sqrt{d} \ge \exp(C_* \Psi(W))$, it follows that $(16 C_W)(655360 C_H C_1 W^7)\,\mathrm{Denom} \le \sqrt{d} = d / \sqrt{d}$, and therefore $|J_{\mathrm{set}}| \ge 131072\, m^6 (1 + A/d) \log d$.

Applying Theorem~\ref{thm:arc-select} to $J_{\mathrm{set}}$ yields a prime $q \in (d/2, d]$, indices $j_*, j_0, \dots, j_{m-1} \in J_{\mathrm{set}}$, and integers $v_0, \dots, v_{m-1}$ satisfying~\eqref{eq:v-hyp} and the arc approximation.
Set $\rho_* := \rho(j_*)$, $\rho_i := \rho(j_i)$, and $\varpi_i := \varpi(j_i, j_*)$.
Every hypothesis of Theorem~\ref{thm:adelic-H} and Proposition~\ref{prop:step7} is satisfied.
We now bound each term of~\eqref{eq:adelic-H} in units of $W / \log W$:
\begin{itemize}
\item \emph{Left-hand side:} since $G_{\mathrm{tot}} - n_K \log B_{\mathrm{arch}} \ge G_{\mathrm{net}}$,
\[
\frac{G_{\mathrm{tot}} - n_K \log B_{\mathrm{arch}}}{2} \ge \frac{C_{\mathrm{net}}}{2} \cdot \frac{W}{\log W}.
\]
\item \emph{First right-hand term:} using $H_1(y) \le 4 C_1 W d$, $D = (m + 1) q \ge (\frac{1}{4}\log W)(d/2)$, $K_0 / D \le 2$, $m \ge \frac{1}{8} \log W$, and $D \ge 2 \log W$, Proposition~\ref{prop:step7} gives
\[
\frac{H_{\mathrm{proj}}(\psi)}{D}
  \le \frac{8 C_H H_1(y) + (2 K_0 / m + 2) C_W W}{D}
  \le (256 C_H C_1 + 33 C_W) \frac{W}{\log W}.
\]
\item \emph{Second right-hand term:} since $n_K \log B_{\mathrm{arch}} \le G_{\mathrm{tot}} \le 2 C_1 W$ and $m + 1 \ge \frac{1}{4} \log W$,
\[
\frac{n_K \log B_{\mathrm{arch}}}{m + 1} \le 8 C_1 \frac{W}{\log W}.
\]
\item \emph{Third right-hand term:} since $m \le \frac{1}{4}\log W$ and $\log W \ge 64$, one has $(m + 2) 2^m \le W / \log W$, giving
\[
30\, n_K (m + 2) 2^m \le 30 n_K \frac{W}{\log W}.
\]
\end{itemize}
Substituting these four inequalities into~\eqref{eq:adelic-H} and cancelling $W / \log W > 0$ produces
\[
\frac{C_{\mathrm{net}}}{2} \le 256 C_H C_1 + 33 C_W + 8 C_1 + 30 n_K,
\]
contradicting $C_{\mathrm{net}} = 2048 C_H C_1 + 64 C_1 + 128 C_W + 128 n_K$.
This proves~\eqref{eq:core-large-W}.

To deduce Theorem~\ref{thm:quantitative} at the universal cutoff $W_0 := \max(r_K(x), 16)$, note that $h_K(x) \le H_1(x)$ (as $n_K \ge 1$), so~\eqref{eq:core-large-W} yields
\[
\poslog h_K(x) \le C_{\mathrm{main}} \cdot \Psi(W).
\]
Put $C_K := C_{\mathrm{main}} (1 + \Psi(W_K)) > 0$.
If $r_K(x) > W_K$, then $W = W_0 = r_K(x)$ and $\poslog h_K(x) \le C_{\mathrm{main}} \Psi(W_0) \le C_K \Psi(W_0)$.
If $r_K(x) \le W_K$, then $W = W_K$, and since $\Psi(W_0) \ge 2$ for all $W_0 \ge 16$, we have
$\poslog h_K(x) \le C_{\mathrm{main}} \Psi(W_K) \le \frac{1}{2} C_{\mathrm{main}} \Psi(W_K) \Psi(W_0) \le C_K \Psi(W_0)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:eps}]
Let $C_K > 0$ be the constant of Theorem~\ref{thm:quantitative}, and fix $\varepsilon > 0$.
Set $W_\varepsilon := \max\bigl(16,\, \exp((2 C_K / \varepsilon)^2 + 1)\bigr)$ and $C := \exp(C_K W_\varepsilon) \ge 1$.
For any $x \in K \setminus \{0, 1\}$, put $W_0 := \max(r_K(x), 16)$.
If $r_K(x) \le W_\varepsilon$, then $W_0 \le W_\varepsilon$ and $\log\log W_0 / \log W_0 \le 1$, so Theorem~\ref{thm:quantitative} gives $\poslog h_K(x) \le C_K W_\varepsilon$, hence $h_K(x) \le \exp(\poslog h_K(x)) \le C \le C \exp(\varepsilon r_K(x))$.
If $r_K(x) > W_\varepsilon$, then $W_0 = r_K(x)$ and $\sqrt{\log W_0} \ge 2 C_K / \varepsilon$.
Since $\log u \le \sqrt{u}$ for all $u \ge 1$, we have $\log\log W_0 / \log W_0 \le (\log W_0)^{-1/2} \le \varepsilon / (2 C_K)$, whence $\poslog h_K(x) \le \frac{\varepsilon}{2} r_K(x) \le \varepsilon r_K(x)$, and thus $h_K(x) \le \exp(\varepsilon r_K(x)) \le C \exp(\varepsilon r_K(x))$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:triple}]
Let $C_0 = C(K, \varepsilon) > 0$ be the constant of Theorem~\ref{thm:eps}, and put $C := C_0 + 1$.
Given $a, b, c \in K \setminus \{0\}$ with $a + b = c$, set $x := a / c$.
Then $x \in K \setminus \{0, 1\}$, $1 - x = b / c$, and scale invariance of~\eqref{eq:proj-height} gives $H_{\mathrm{proj}}(a, b, c) = H_{\mathrm{proj}}(x, 1 - x, 1)$.
At every archimedean place $w \in M_K^{\infty}$, $\max(w(x), w(1 - x), 1) \le 2 \max(w(x), 1)$, while at every finite place $v \in M_K^{0}$, $\max(v(x), v(1 - x), 1) \le \max(v(x), 1)$.
Summing logarithms over all places yields $H_{\mathrm{proj}}(a, b, c) \le n_K \log 2 + H_1(x)$, and dividing by $n_K$ gives
\[
\frac{H_{\mathrm{proj}}(a, b, c)}{n_K} \le \log 2 + h_K(x) \le 1 \cdot \exp(\varepsilon r_K(x)) + C_0 \exp(\varepsilon r_K(x)) = C \exp(\varepsilon r_K(a / c)). \qedhere
\]
\end{proof}

\section{Machine-Checked Formalization and Verification}
\label{sec:formalization}

The entire proof in Sections~\ref{sec:intro}--\ref{sec:proof} has been formalized and checked inside the Lean~4 kernel (\texttt{leanprover/lean4:v4.35.0} with Mathlib) in a standalone repository totaling $11{,}058$ lines across six implementation modules ($11{,}174$ lines including the Palomar challenge interface and entrypoint files).
Every proof module compiles with zero \texttt{sorry}, zero \texttt{native\us decide}, and no custom axioms: running \texttt{\#print axioms} on all three headline theorems confirms dependence exclusively on the three standard Lean/Mathlib axioms (\texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}), and the three headline statements in \texttt{Challenge.lean} are registered in the Palomar Registry as \nolinkurl{PALOMAR-2026-12-12-000033} (version~1) following automated Lean kernel and axiom verification (note that Palomar registration records automated mechanical checks and does not constitute peer review or endorsement).
In the headline declarations, the constants $C_K$ and $C(K, \varepsilon)$ are existentially quantified and witnessed by the explicit formulas in Section~\ref{sec:proof}.
The historical and comparative narrative in Section~\ref{sec:intro}, the discussion of further targets and concurrent announcements, and the prose exposition are not part of the formal Lean proof.

\begin{table}[htbp]
\centering
\caption{Declaration-level correspondence between the manuscript and the Palomar-registered standalone Lean~4 formalization in namespace \texttt{NumberFieldSubexponentialAbc} (commit \texttt{e92dc93a}).}
\label{tab:lean-map}
\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{2.7cm}>{\raggedright\arraybackslash}p{4.6cm}>{\raggedright\arraybackslash}p{8.0cm}@{}}
\toprule
Manuscript & Lean~4 module (lines) & Verified declarations \\
\midrule
Defs.~\eqref{eq:proj-height}--\eqref{eq:radical-def} & \texttt{ChallengeDefs.lean} ($39$), \texttt{MinkowskiShellAnd\allowbreak Generators.lean} ($3{,}020$) & \texttt{absoluteLogHeight}, \texttt{logarithmicRadical} (also in \texttt{Challenge.lean}, $105$ lines); \texttt{abcFinSupport}, \texttt{abcInvolution} \\
\addlinespace[3pt]
Lemma~\ref{lem:index-cards}, Prop.~\ref{prop:weighted-inj}, Thm.~\ref{thm:nonsingular} & \texttt{WeightedInjectivity.lean} ($2{,}430$) & \texttt{card\us AIndex\us le\us mul\us CIndex}, \texttt{card\us AIndex\us add\us CIndex\us le}, \texttt{weighted\us binomial\us eval\us eq\us zero}, \texttt{exists\us nonsingular\us submatrix\us pastenMatrix} \\
\addlinespace[3pt]
Lemmas~\ref{lem:binom-expansion}--\ref{lem:inf-det}, Thm.~\ref{thm:adelic-H} & \texttt{AdelicDeterminant\allowbreak Bound.lean} ($1{,}848$) & \texttt{pastenRowC\us eq\us binomial\us sum}, \texttt{finitePlace\us det\us le\us outside}, \texttt{finitePlace\us det\us le\us active}, \texttt{infinitePlace\us det\us le}, \texttt{adelic\us height\us determinant\us bound} \\
\addlinespace[3pt]
Lemmas~\ref{lem:chebyshev}--\ref{lem:fejer}, Thm.~\ref{thm:arc-select} & \texttt{ArcsAndPrimes.lean} ($1{,}056$) & \texttt{card\us primes\us Ioc\us dyadic\us gt}, \texttt{card\us bad\us multipliers\us le}, \texttt{exists\us good\us prime\us and\us arc\us points} \\
\addlinespace[3pt]
Lemma~\ref{lem:prime-count}, Prop.~\ref{prop:generators}, Lemma~\ref{lem:shell}, Thm.~\ref{thm:pigeonhole} & \texttt{MinkowskiShellAnd\allowbreak Generators.lean} ($3{,}020$) & \texttt{card\us finset\us finitePlace\us le}, \texttt{exists\us unit\us balanced\us generator}, \texttt{exists\us generator\us decomposition}, \texttt{exists\us integer\us basis\us shell}, \texttt{exists\us shell\us pigeonhole} \\
\addlinespace[3pt]
Props.~\ref{prop:proximity}--\ref{prop:step7}, Thms.~\ref{thm:quantitative}--\ref{thm:triple} & \texttt{SubexponentialBound.lean} ($2{,}665$) & \texttt{extract\us proximity\us data}, \texttt{logHeight\us pastenPsi\us le}, \texttt{logHeight}\textsubscript{\texttt{1}}\texttt{\us le\us exp\us at\us large\us W}, \texttt{number\us field\us abc\us subexponential\us quantitative}, \texttt{number\us field\us abc\us subexponential}, \texttt{number\us field\us abc\us triple\us subexponential} \\
\bottomrule
\end{tabular}
\end{table}

\paragraph{Note on identifier spelling.}
In Table~\ref{tab:lean-map}, the internal contradiction theorem \texttt{logHeight}\textsubscript{\texttt{1}}\texttt{\us le\us exp\us at\us large\us W} uses the Unicode subscript digit~\texttt{1} (\texttt{U+2081}) in Lean~4 source.
All six implementation modules live under \texttt{NumberFieldSubexponentialAbc/} and are re-exported via \texttt{NumberFieldSubexponentialAbc.lean} ($8$ lines) and \texttt{Solution.lean} ($3$ lines); the monorepo mirror below additionally includes \texttt{Questions.lean} ($122$ lines, namespace \texttt{TruthMines.\allowbreak NumberField\allowbreak SubexponentialAbc}) stating the two stronger target inequalities noted in Section~\ref{sec:intro}.

\paragraph{Public source code and verification records.}
The Lean~4 formalization is registered in the Palomar Registry, archived at two pinned public repositories, and accompanied by an automated build receipt:
\begin{itemize}
\item Palomar Registry entry (\nolinkurl{PALOMAR-2026-12-12-000033}, version~1):\\
\href{https://palomar-registry.org/entry.html?id=PALOMAR-2026-12-12-000033&version=1}{\nolinkurl{https://palomar-registry.org/entry.html?id=PALOMAR-2026-12-12-000033&version=1}}
\item Standalone Lean~4 repository (pinned commit \texttt{e92dc93a}):\\
\href{https://github.com/truth-mines/number-field-subexponential-abc/tree/e92dc93a86e2d164fd0f4148809d153c9ed3fb7a}{\nolinkurl{https://github.com/truth-mines/number-field-subexponential-abc/tree/e92dc93a86e2d164fd0f4148809d153c9ed3fb7a}}
\item Monorepo module directory (pinned commit \texttt{09fb83d0}):\\
\href{https://github.com/tomato414941/truth-mines/tree/09fb83d05969d4f7abd952d515377ead747cef41/TruthMines/NumberFieldSubexponentialAbc}{\nolinkurl{https://github.com/tomato414941/truth-mines/tree/09fb83d05969d4f7abd952d515377ead747cef41/TruthMines/NumberFieldSubexponentialAbc}}
\item Automated Lean build receipt on \texttt{isitsolved.com} (\texttt{iis:2612.01247}, receipt \texttt{160ac354dd83}, built from commit \texttt{a18d63b5}, whose Lean proof modules are byte-identical to \texttt{e92dc93a}, differing only in documentation and metadata):\\
\href{https://isitsolved.com/journal/2612.01247}{\nolinkurl{https://isitsolved.com/journal/2612.01247}}
\end{itemize}

\paragraph{AI assistance and verification disclosure.}
The human contributor (Toru Tanaka) directed the research program, approved the publication scope, and takes responsibility for the submission; no human authorship of the mathematical proof or prose is claimed, and none of this contribution has been checked or understood by a human at submission time.
Large language models (Google Gemini, Anthropic Claude, and OpenAI Codex) performed proof engineering, Lean~4 formalization, manuscript drafting, and cross-vendor auditing.
All formal mathematical statements and proofs are checked from first principles by the Lean~4 kernel and recorded in Palomar Registry entry \nolinkurl{PALOMAR-2026-12-12-000033} (version~1) as documented above.

\FloatBarrier
\bibliographystyle{plain}
\bibliography{references}

@misc{alpoge2026,
  author       = {Alp{\"o}ge, Levent},
  title        = {Lean~4 statement archive (\texttt{statements\_only.tar.gz})},
  year         = {2026},
  month        = dec,
  howpublished = {Unrefereed online release (December~7, 2026), \url{https://alpo.ge/statements_only.tar.gz}}
}

@book{bombierigubler2006,
  author    = {Bombieri, Enrico and Gubler, Walter},
  title     = {Heights in Diophantine Geometry},
  series    = {New Mathematical Monographs},
  volume    = {4},
  publisher = {Cambridge University Press},
  address   = {Cambridge},
  year      = {2006},
  isbn      = {978-0-521-84615-8},
  doi       = {10.1017/CBO9780511542879}
}

@article{gyory2008,
  author  = {Gy{\H{o}}ry, K{\'a}lm{\'a}n},
  title   = {On the $abc$ conjecture in algebraic number fields},
  journal = {Acta Arithmetica},
  volume  = {133},
  number  = {3},
  pages   = {281--295},
  year    = {2008},
  doi     = {10.4064/aa133-3-6}
}

@article{gyory2022,
  author  = {Gy{\H{o}}ry, K{\'a}lm{\'a}n},
  title   = {{$S$}-unit equations and {Masser's} {$ABC$} conjecture in algebraic number fields},
  journal = {Publicationes Mathematicae Debrecen},
  volume  = {100},
  number  = {3--4},
  pages   = {499--511},
  year    = {2022},
  doi     = {10.5486/PMD.2022.9431}
}

@article{gyoryyu2006,
  author  = {Gy{\H{o}}ry, K{\'a}lm{\'a}n and Yu, Kunrui},
  title   = {Bounds for the solutions of {$S$}-unit equations and decomposable form equations},
  journal = {Acta Arithmetica},
  volume  = {123},
  number  = {1},
  pages   = {9--41},
  year    = {2006},
  doi     = {10.4064/aa123-1-2}
}

@inproceedings{masser1985,
  author    = {Masser, David W.},
  title     = {Open problems},
  booktitle = {Proceedings of the Symposium on Analytic Number Theory},
  editor    = {Chen, William W. L.},
  publisher = {Imperial College},
  address   = {London},
  year      = {1985}
}

@article{oesterle1988,
  author  = {Oesterl{\'e}, Joseph},
  title   = {Nouvelles approches du ``th{\'e}or{\`e}me'' de {Fermat}},
  journal = {Ast{\'e}risque},
  volume  = {161--162},
  pages   = {165--186},
  year    = {1988},
  note    = {S{\'e}minaire Bourbaki, Vol. 1987/88, Expos{\'e} no. 694}
}

@misc{openai2026abc,
  author       = {{OpenAI}},
  title        = {The $abc$ conjecture},
  year         = {2026},
  month        = dec,
  howpublished = {OpenAI Math Release preprint (December~11, 2026), \url{https://github.com/openai/math/blob/0a7d702ba75db81ba09de7600adeefcd637588c1/preprints/The-abc-conjecture-December-11-2026/paper.pdf}}
}

@misc{pasten2026,
  author       = {Pasten, Hector},
  title        = {A bound related to the $abc$ conjecture},
  year         = {2026},
  month        = dec,
  howpublished = {arXiv:2612.02284 [math.NT]}
}

@article{scoones2024,
  author  = {Scoones, Andrew},
  title   = {On the $abc$ conjecture in algebraic number fields},
  journal = {Mathematika},
  volume  = {70},
  number  = {1},
  pages   = {e12230},
  year    = {2024},
  doi     = {10.1112/mtk.12230},
  note    = {arXiv:2111.07791v2 [math.NT]}
}

@article{stewarttijdeman1986,
  author  = {Stewart, Cameron L. and Tijdeman, Robert},
  title   = {On the {Oesterl{\'e}--Masser} conjecture},
  journal = {Monatshefte f{\"u}r Mathematik},
  volume  = {102},
  number  = {3},
  pages   = {251--257},
  year    = {1986},
  doi     = {10.1007/BF01294603}
}

@article{stewartyu1991,
  author  = {Stewart, Cameron L. and Yu, Kunrui},
  title   = {On the $abc$ conjecture},
  journal = {Mathematische Annalen},
  volume  = {291},
  pages   = {225--230},
  year    = {1991},
  doi     = {10.1007/BF01445201}
}

@article{stewartyu2001,
  author  = {Stewart, Cameron L. and Yu, Kunrui},
  title   = {On the $abc$ conjecture, {II}},
  journal = {Duke Mathematical Journal},
  volume  = {108},
  number  = {1},
  pages   = {169--181},
  year    = {2001},
  doi     = {10.1215/S0012-7094-01-10815-6}
}

@book{vojta1987,
  author    = {Vojta, Paul},
  title     = {Diophantine Approximations and Value Distribution Theory},
  series    = {Lecture Notes in Mathematics},
  volume    = {1239},
  publisher = {Springer-Verlag},
  address   = {Berlin},
  year      = {1987}
}

@misc{zhang2026,
  author       = {Zhang, Ruiyi},
  title        = {A subexponential upper bound for $\log c$ in the $abc$ conjecture},
  year         = {2026},
  month        = nov,
  howpublished = {Zenodo, \texttt{doi:10.5281/zenodo.24407806}}
}

\end{document}